\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=2.9cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  pdftitle={The Denjoy-Wolff property without Kobayashi visibility on smooth convex domains}]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{result}[theorem]{Result}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newlist{concl}{enumerate}{1}
\setlist[concl]{label=\textup{(\arabic*)},leftmargin=2.4em,itemsep=2pt,topsep=3pt,beginpenalty=10000}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\D}{\mathbb{D}}
\newcommand{\Om}{\Omega}
\newcommand{\eps}{\varepsilon}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}

\newcommand{\atanh}{\operatorname{arctanh}}
\newcommand{\arsinh}{\operatorname{arsinh}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\Y}{\mathbf{Y}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\gp}[2]{(#1\,|\,#2)_o}

\begin{document}

\title[The Denjoy--Wolff property without visibility]{The Denjoy--Wolff property without Kobayashi visibility on smooth convex domains}

\author{Amar Deep Sarkar}
\address{ADS: Department of Mathematics, Indian Institute of Technology Bhubaneswar, Argul 752051, India}
\email{amar@iitbbs.ac.in}


\begin{abstract}
For every $N\ge2$, we construct a bounded convex domain in $\C^N$ with $C^\infty$-smooth boundary which has the Denjoy--Wolff property but is not visible with respect to the Kobayashi distance. The boundary of this domain contains no non-constant analytic disc, the iterates of every self-map of the domain which is nonexpansive for the Kobayashi distance and has no fixed points converge to a boundary point, and every Kobayashi geodesic ray lands. We also study its sequential horospheres. If a sequence converging to a boundary point returns infinitely often to one of its own horospheres, then all of its horospheres touch the boundary only at that point, whereas there are other sequences all of whose horospheres touch the boundary along a real line segment. This disproves two conjectures of Bracci and \"Okten and answers a question of theirs. Finally, we obtain bounded $\C$-convex domains with $C^\infty$-smooth boundary which are not convex, have the Denjoy--Wolff property and are not visible.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $D$ be a bounded convex domain in $\C^N$, and let $k_D$ denote its Kobayashi distance. In this paper, we study the relation between two properties of $D$: the convergence of the iterates of holomorphic self-maps of $D$ to a boundary point, and the visibility of $D$ with respect to $k_D$. We begin with the first one. Throughout the paper, $f^n$ denotes the $n$-th iterate of a map $f:D\to D$.

\begin{definition}\label{def:dw}
Let $D\subset\C^N$ be a bounded convex domain. We say that $D$ has the \emph{Denjoy--Wolff property} if for every holomorphic map $f:D\to D$ without fixed points there is a point $p\in\partial D$ such that $f^n\to p$ uniformly on compact subsets of $D$.
\end{definition}

This is \cite[Definition~4.1]{BO} in a slightly different formulation. The convexity of $D$ plays the following role. Let $f$ be a holomorphic self-map of a bounded convex domain $D$. If $f$ has a fixed point, then all orbits of $f$ are relatively compact in $D$, because $f$ does not increase the Kobayashi distance from the fixed point. If $f$ has no fixed points, then the orbits of $f$ leave every compact subset of $D$; see Result~\ref{res:divergence} below. Hence a bounded convex domain $D$ has the Denjoy--Wolff property if and only if every holomorphic map $f:D\to D$ has the following property:
\begin{equation}\label{eq:dichotomy}
\begin{split}
&\text{either the orbit }\{f^n(P):n\ge1\}\text{ is relatively compact in }D\text{ for every }P\in D,\\
&\text{or there is }p\in\partial D\text{ such that }f^n\to p\text{ uniformly on compact subsets of }D .
\end{split}
\end{equation}
On a domain which is not convex, there may be holomorphic self-maps which have no fixed points, but whose orbits are relatively compact. An example is given by the rotations of an annulus which are not the identity. Therefore, if a bounded domain $D$ is not convex, we say that $D$ has the Denjoy--Wolff property if \eqref{eq:dichotomy} holds for every holomorphic map $f:D\to D$; see \cite[Definition~1.1]{BOF} and \cite[Definition~1.13]{RS}. We shall need this only when we mention results about such domains, and in Section~\ref{sec:cconvex}.

The classical theorem of Denjoy \cite{De} and Wolff \cite{W} says that the unit disc $\D\subset\C$ has this property. It was extended to the unit ball of $\C^N$ by Herv\'e \cite{He}, and to bounded strongly convex domains with $C^2$-smooth boundary by Abate \cite{A88}. Budzy\'nska \cite{Bu} proved it for all bounded strictly convex domains, without any assumption on the regularity of the boundary. Abate and Raissy \cite{AR} gave a simpler proof, which applies to all maps that do not increase the Kobayashi distance, and estimated the set of limit points of the orbits in an arbitrary bounded convex domain, and Huczek and Wi\'snicki \cite{HW} considered geodesic spaces. Another approach goes back to Karlsson \cite{K}, who obtained a theorem of Denjoy--Wolff type for Gromov hyperbolic spaces. Bracci, Gaussier and Zimmer \cite[Corollary~1.8]{BGZ} used it to show that a bounded convex domain has the Denjoy--Wolff property if its Kobayashi distance is Gromov hyperbolic. By Zimmer \cite[Theorem~1.1]{Z}, this covers all bounded convex domains of finite type with $C^\infty$-smooth boundary. On the other hand, the bidisc does not have the Denjoy--Wolff property: if $g:\D\to\D$ is a holomorphic map without fixed points, then the iterates of $(z_1,z_2)\mapsto(z_1,g(z_2))$ do not converge to a constant.

A geometric property which implies the Denjoy--Wolff property is visibility. Roughly speaking, it means that geodesics joining points close to two distinct boundary points bend into the domain. For the Kobayashi distance, this notion was introduced by Bharali and Zimmer \cite{BZ}. They showed that Goldilocks domains are visible, and obtained a Wolff--Denjoy theorem for taut Goldilocks domains \cite[Theorem~1.10]{BZ}. This theorem was extended to all taut visibility domains by Bharali and Maitra \cite[Theorem~1.8]{BM}, and to a weaker form of visibility by Chandel, Maitra and Sarkar \cite{CMS}. These papers work with almost-geodesics, because, in general, two points of a domain need not be joined by a geodesic. In a bounded convex domain this is always possible, and one can use a simpler definition; see \cite{BNT}.

Let $D\subset\C^N$ be a bounded domain. A \emph{geodesic} of $D$ is a map $\gamma:I\to D$, where $I\subset\R$ is an interval, such that $k_D(\gamma(s),\gamma(t))=|s-t|$ for all $s,t\in I$. It is called a \emph{geodesic segment} joining $\gamma(a)$ to $\gamma(b)$ if $I=[a,b]$, and a \emph{geodesic ray} if $I=[0,\infty)$. A geodesic ray $\sigma$ \emph{lands} at a point $p\in\partial D$ if $\sigma(t)\to p$ as $t\to\infty$.

\begin{definition}\label{def:visible}
Let $D\subset\C^N$ be a bounded domain such that any two points of $D$ can be joined by a geodesic segment. We say that $D$ is \emph{visible} if for any two distinct points $p,q\in\partial D$ there are neighborhoods $U$ of $p$ and $V$ of $q$ in $\C^N$ and a compact set $K\subset D$ such that every geodesic segment joining a point of $U\cap D$ to a point of $V\cap D$ intersects $K$.
\end{definition}

A bounded convex domain with $C^\infty$-smooth boundary is visible if all but finitely many of its boundary points are of finite type, by Bracci, Nikolov and Thomas \cite[Theorem~1.1]{BNT}. Bounded strictly convex domains are visible by Nikolov and Sarkar \cite[Theorem~1]{NSa}, and so are, more generally, bounded $\C$-strictly convex domains by Nikolov \cite[Theorem~2]{N}. Every visible bounded convex domain has the Denjoy--Wolff property. This goes back to \cite[Theorem~1.8]{BM}; see also \cite[Section~4]{BO} and the end of Section~\ref{sec:prelim} below.

We are interested in the converse. In the plane it is false: by Benini and Bracci \cite[Corollary~1.6]{BB}, there are bounded simply connected domains which have the Denjoy--Wolff property and are not visible, and Rawat and Sarkar \cite{RS} showed that this also happens for infinitely connected domains. These domains are not convex. Indeed, a bounded convex domain in $\C$ is a Jordan domain, and so it has both properties by the Riemann mapping theorem and Carath\'eodory's extension theorem. In higher dimensions, Bracci and \"Okten \cite[Theorem~1.2]{BOF} constructed a bounded convex domain in $\C^2$ with $C^\infty$-smooth boundary which does not have the Denjoy--Wolff property, although its boundary contains no non-constant analytic disc. As usual, we say that the boundary of a domain $D\subset\C^N$ contains no non-constant analytic disc if every holomorphic map $\varphi:\D\to\C^N$ with $\varphi(\D)\subset\partial D$ is constant. Subsequently, they conjectured that a bounded convex domain is visible if and only if it has the Denjoy--Wolff property \cite[Conjecture~4.9]{BO}. More generally, it was not known whether, for Kobayashi hyperbolic domains in $\C^N$ with $N\ge2$, the Denjoy--Wolff property is weaker than visibility; see \cite[Remark~1.12]{RS}. The aim of this paper is to disprove the conjecture of Bracci and \"Okten by means of an explicit example.

Let $N\ge2$. We write the points of $\C^N$ as $(z,w)$, where $z\in\C$ and $w=(w_1,\dots,w_{N-1})\in\C^{N-1}$, and we put $y:=\im z$ and $u:=\re w_1$. Let $\eps:=10^{-3}$, and for $\tau,x\in\R$ let
\begin{equation}\label{eq:profiles}
G(\tau):=\int_0^{\max\{\tau,0\}}\exp(-r^{-1/4})\,dr,\qquad
h(x):=\begin{cases}\exp(-1/x)&\text{if }x>0,\\0&\text{if }x\le0.\end{cases}
\end{equation}
Both functions are smooth, and they vanish to infinite order at the origin. We consider
\begin{equation}\label{eq:domain}
\begin{split}
\rho(z,w)&:=\norm{w}^2-u+G(y^2-u)+G(|z|^2-1)+\eps h(u)|z|^2,\\
\Om&:=\{(z,w)\in\C^N:\rho(z,w)<0\},
\end{split}
\end{equation}
and the real segment $F:=[-1,1]\times\{0\}\subset\C\times\C^{N-1}$, on which $\rho$ vanishes. The terms of $\rho$ have the following roles. The inequality $\norm{w}^2<u$ describes a ball in $\C^{N-1}$ whose boundary contains the origin. The term $G(y^2-u)$ makes $\Om$ thin in the direction of $y=\im z$ near $F$, the term $G(|z|^2-1)$ keeps $z$ bounded, and the last term makes the boundary strongly convex outside $F$.

Recall that a map $T:D\to D$ is \emph{$k_D$-nonexpansive} if $k_D(T(P),T(Q))\le k_D(P,Q)$ for all $P,Q\in D$. Our first main result shows that $\Om$ is not visible, although its nonexpansive self-maps and its geodesic rays behave like those of a visible domain.

\begin{theorem}\label{thm:main}
Let $N\ge2$, and let $\Om\subset\C^N$ be the domain given by \eqref{eq:domain}. Then $\Om$ is a bounded convex domain with $C^\infty$-smooth boundary, $\partial\Om$ is strongly convex at every point of $\partial\Om\setminus F$, and the following hold.
\begin{concl}
\item The boundary $\partial\Om$ contains no non-constant analytic disc.
\item If $T:\Om\to\Om$ is a $k_\Om$-nonexpansive map without fixed points, then there is a point $p\in\partial\Om$ such that $T^n\to p$ uniformly on compact subsets of $\Om$.
\item Every geodesic ray of $\Om$ lands at a point of $\partial\Om$.
\item There exist sequences $(P_j^-)$ and $(P_j^+)$ in $\Om$ converging to $(-1/2,0)$ and $(1/2,0)$, respectively, such that for every compact set $K\subset\Om$ there is $j_0$ with the following property: if $j\ge j_0$, then no geodesic segment joining $P_j^-$ to $P_j^+$ intersects $K$.
\end{concl}
\end{theorem}

Since holomorphic self-maps of $\Om$ are $k_\Om$-nonexpansive, parts (2) and (4) give the following result.

\begin{corollary}\label{cor:main}
For every $N\ge2$ there exists a bounded convex domain in $\C^N$ with $C^\infty$-smooth boundary which has the Denjoy--Wolff property and is not visible.
\end{corollary}

\begin{remark}\label{rem:main}
Corollary~\ref{cor:main} disproves \cite[Conjecture~4.9]{BO}. Parts (3) and (4) of Theorem~\ref{thm:main} give an affirmative answer to \cite[Question~3.10]{BO}, which asks for a bounded convex domain that is not visible although all of its geodesic rays land. Since part (4) concerns all geodesic segments joining $P_j^-$ to $P_j^+$, the points $(-1/2,0)$ and $(1/2,0)$ are not even essentially visible in the sense of \cite[Definition~3.1]{BO}. In Section~\ref{sec:complements} we shall see that $\Om$ is not complex visible either. By \cite[Theorem~4.5]{BO}, each of these two weaker forms of visibility implies the Denjoy--Wolff property for bounded convex domains without non-constant analytic discs in the boundary. Thus part (2) cannot be deduced from that theorem.

Every point of $F$ is of infinite type, since $\rho(z,0)=G(y^2)+G(|z|^2-1)$ vanishes to infinite order at every point of $[-1,1]$. By \cite[Theorem~1.1]{BNT}, every domain as in Corollary~\ref{cor:main} has infinitely many boundary points of infinite type. Smoothly bounded convex domains which are not visible and have no non-constant analytic disc in the boundary were already known; see \cite[Section~5]{BNT}.
\end{remark}

We shall deduce parts (2) and (3) of Theorem~\ref{thm:main} from a result about horospheres. Their use in iteration theory goes back to Wolff's lemma: if a holomorphic map $f:\D\to\D$ has no fixed points, then there is a point of $\partial\D$ such that $f$ maps every horodisc centered at this point into itself. Abate \cite{A88} introduced horospheres with respect to the Kobayashi distance and extended Wolff's lemma to them. A bounded simply connected domain in $\C$ has the Denjoy--Wolff property if and only if the closure of each of its Busemann horospheres meets the boundary in exactly one point, by a theorem of Benini and Bracci \cite[Theorem~1.4]{BB}. For bounded convex domains in $\C^N$, Bracci and \"Okten \cite{BO} work with horospheres which are defined by sequences. To introduce them, let $D\subset\C^N$ be a bounded domain, fix a point $o\in D$, which we call the \emph{pole}, and put $d(P):=k_D(o,P)$ for $P\in D$.

\begin{definition}\label{def:horosphere}
Let $\Y=(Y_j)$ be a sequence in $D$ converging to a point of $\partial D$. For $R>0$, the \emph{sequential horosphere} of $\Y$ with radius $R$ is the set
\begin{equation}\label{eq:horosphere}
E_R(\Y):=\Big\{P\in D:\limsup_{j\to\infty}\big[k_D(P,Y_j)-d(Y_j)\big]<\tfrac12\log R\Big\},
\end{equation}
and its \emph{contact set} is $\tr E_R(\Y):=\overline{E_R(\Y)}\cap\partial D$. We say that $\Y$ is \emph{admissible} if there is $S>0$ such that $Y_j\in E_S(\Y)$ for infinitely many $j$.
\end{definition}

The sets $E_R(\Y)$ are those of \cite[Definition~4.6]{BO}. If $\Y$ converges to $p$, we say that they are \emph{centered} at $p$. In $\Om$ they are never empty; see Lemma~\ref{lem:center}. A change of the pole replaces $E_R(\Y)$ by a set lying between $E_{R/c}(\Y)$ and $E_{cR}(\Y)$, where $c\ge1$ depends only on the two poles. Hence the notion of an admissible sequence and the statements below, which concern $\tr E_R(\Y)$ for every $R>0$, do not depend on $o$.

Let $D$ be a bounded convex domain whose boundary contains no non-constant analytic disc. Bracci and \"Okten showed that $D$ has the Denjoy--Wolff property if the contact set of each of its sequential horospheres is a single point (see the text after \cite[Proposition~4.7]{BO}), and they conjectured that the converse is also true \cite[Conjecture~4.8]{BO}. However, not all sequences are needed in order to prove the Denjoy--Wolff property. Let $T$ be a $k_D$-nonexpansive self-map of $D$ with $d(T^n(o))\to\infty$. We call $T^n(o)$ a \emph{record point} of the orbit of $o$ if $d(T^n(o))\ge d(T^l(o))$ for $0\le l\le n$. We shall see in Section~\ref{sec:prelim} that the iterates of $T$ can be studied by means of sequences of record points, and the landing of a geodesic ray $\sigma$ by means of sequences $(\sigma(t_j))$ with $t_j\to\infty$. Sequences of these two kinds are admissible if they converge to a boundary point. Our second main result shows that in $\Om$ the contact sets of admissible sequences are as small as possible, and that this is not true for all sequences. In $\Om$, we always take the pole $o:=(0,e_1/2)$, where $e_1:=(1,0,\dots,0)\in\C^{N-1}$.

\begin{theorem}\label{thm:contact}
Let $\Om$ be as in Theorem~\ref{thm:main}.
\begin{concl}
\item If $\Y$ is an admissible sequence in $\Om$ converging to a point $p\in\partial\Om$, then $\tr E_R(\Y)=\{p\}$ for every $R>0$.
\item There exist sequences $\Y$ and $\Y'$ in $\Om$, both converging to $p_*:=(0,0)$, such that $\tr E_R(\Y)=F$ and $\tr E_R(\Y')=\{p_*\}$ for every $R>0$.
\end{concl}
\end{theorem}

\begin{remark}\label{rem:contact}
Since $\Om$ has the Denjoy--Wolff property, part (2) shows that the converse conjectured in \cite[Conjecture~4.8]{BO} is false. The other implication in that conjecture is the theorem of Bracci and \"Okten quoted above; it also follows from Proposition~\ref{prop:test} below. Part (1) explains why $\Om$ has the Denjoy--Wolff property although some of its sequential horospheres touch the boundary along a segment. It also shows that the sequence $\Y$ in part (2) is not admissible, i.e., each of its horospheres contains only finitely many of the points $Y_j$.
\end{remark}

We outline the proofs of the two theorems. In $\Om$ we have $G(y^2-u)<u$, and by the definition of $G$ this gives $|y|\le C(\log(1/u))^{-2}$ for small $u$, where $C$ is a constant. Thus $\Om$ is thin in the direction of $y=\im z$ near $F$. It follows that the speed of the $z$-coordinate of a holomorphic disc in $\Om$, and hence also of a geodesic segment contained in a complex geodesic, is at most of order $(\log(1/u))^{-2}$. If $\norm{w}$ decays exponentially in the distance from $o$ along such a segment, then $\log(1/u)$ grows at least linearly in this distance, and the speed of the $z$-coordinate is integrable. In this way we shall see that two points of $\Om$ with a large Gromov product are close to each other if $\norm{w}$ is exponentially small, in terms of the distance from $o$, at both of them (Proposition~\ref{prop:estimates}). All points of a horosphere centered at a point of $F$ satisfy this condition (Proposition~\ref{prop:trace}), and if the defining sequence is admissible, then so do infinitely many of its terms. This gives Theorem~\ref{thm:contact}(1), and parts (2) and (3) of Theorem~\ref{thm:main} follow by an argument with record points which goes back to Karlsson.

Points which approach $F$ tangentially need not satisfy this condition, and this is the reason why $\Om$ is not visible. A point $(0,\lambda e_1)$, $\lambda\in\C$, belongs to $\Om$ if and only if $|\lambda|^2<\re\lambda$, i.e., if $\lambda$ lies in a certain disc $B$ whose boundary contains the origin. For small $s>0$, we consider $\lambda\in B$ with real part about $s$ which are so close to $\partial B$ that the distance from $o$ to $(0,\lambda e_1)$ is about $1/(32s)$. At these points, $\norm{w}=|\lambda|$ is still of size $\sqrt s$, and so it is not exponentially small in terms of the distance from $o$. Near them, $\Om$ contains the product of a thin rectangle of height $\sqrt s$ in the $z$-plane and a disc in the $w_1$-plane, and the Kobayashi distance of a product is the maximum of the distances of its factors. To change $z$ by a fixed amount inside the rectangle, a distance of at most $2/\sqrt s$ is sufficient, which is much smaller than $1/(32s)$. Therefore, $z$ can change while $w_1$ moves inside the disc, and no additional distance is needed. This leads to part (4) of Theorem~\ref{thm:main} and to the sequence $\Y$ in Theorem~\ref{thm:contact}(2).

The paper is organized as follows. Section~\ref{sec:prelim} contains preliminaries on the Gromov product and on horospheres, and Section~\ref{sec:domain} deals with the convexity of $\Om$. The estimates mentioned above are proved in Section~\ref{sec:displacement}, and the two theorems in Sections~\ref{sec:contact} and~\ref{sec:tangent}. The last two sections contain some further results. In Section~\ref{sec:cconvex}, a projective transformation of $\Om$ gives bounded $\C$-convex domains with $C^\infty$-smooth boundary which are not convex, have the Denjoy--Wolff property and are not visible (Corollary~\ref{cor:projective}). In Section~\ref{sec:complements}, we show that $\Om$ is not complex visible (Proposition~\ref{prop:complexvisible}). We also show that the number $1/4$ in \eqref{eq:profiles} may be replaced by any number in $(0,1/2)$, whereas the Denjoy--Wolff property fails for the numbers in $[1/2,\infty)$ (Theorem~\ref{thm:exponent}). Finally, we give two conditions which are necessary for the convergence of iterates on a bounded convex domain: complex geodesics have limits along horodiscs, and geodesic rays land (Proposition~\ref{prop:necessary}). Together, they are not sufficient for the Denjoy--Wolff property, even if all complex geodesics extend continuously to $\overline\D$ (Theorem~\ref{thm:notsufficient}). Hence the characterization of Benini and Bracci \cite[Theorem~1.4]{BB} for simply connected domains in $\C$, which requires that Riemann maps have limits along horodiscs, does not extend to bounded convex domains in this form.

\section{Preliminaries}\label{sec:prelim}

In this section, we fix some notation and recall the results of other authors that we shall use. Then we show that the convergence of iterates and the landing of geodesic rays follow from a property of the contact sets of admissible sequences.

\subsection{Notations and conventions}
\begin{itemize}[leftmargin=1.5em,itemsep=2pt,topsep=3pt]
\item $\D$ is the open unit disc in $\C$, $\Aut(\D)$ is the group of its holomorphic automorphisms, and $B(a;r)$ is the open disc in $\C$ with center $a$ and radius $r$. For $a,b\in\C^N$, $[a,b]$ is the real segment joining $a$ and $b$. It is non-degenerate if $a\neq b$.
\item The Kobayashi distance is normalized so that $k_\D(0,t)=\atanh t=\tfrac12\log\frac{1+t}{1-t}$ for $0\le t<1$.
\item $\norm{\cdot}$ is the Euclidean norm, and $\langle\cdot,\cdot\rangle$ is the Hermitian inner product on $\C^N$, linear in the first entry. Boundaries, closures and limits at the boundary are taken with respect to the Euclidean topology.
\item A metric space is proper if its closed balls are compact, and it is geodesic if any two of its points can be joined by a geodesic segment.
\item For a map $T:D\to D$, $T^0$ is the identity. The sequence $(T^n)$ is \emph{compactly divergent} if for any two compact sets $K,L\subset D$ there is $n_0$ such that $T^n(K)\cap L=\emptyset$ for every $n\ge n_0$.
\item $C$ denotes a positive constant which depends only on the domain $\Om$ of Theorem~\ref{thm:main} and on its pole $o$. Its value may change from line to line. Dependence on other quantities is shown by subscripts.
\end{itemize}

\subsection{The Kobayashi distance on bounded convex domains}
Let $D\subset\C^N$ be a bounded convex domain. Then $(D,k_D)$ is a proper geodesic metric space, and $k_D$ induces the Euclidean topology on $D$; see \cite{A89}. A holomorphic map $\varphi:\D\to D$ is called a \emph{complex geodesic} of $D$ if $k_D(\varphi(a),\varphi(b))=k_\D(a,b)$ for all $a,b\in\D$. Complex geodesics will allow us to estimate the speed of geodesic segments in $\Om$. Their existence is guaranteed by the following result.

\begin{result}[Lempert, Royden--Wong; see {\cite[Theorem~2.6.19 and Proposition~2.6.22]{A89}}]\label{res:geodesics}
Let $D\subset\C^N$ be a bounded convex domain.
\begin{concl}
\item For any two distinct points $P,Q\in D$ there is a complex geodesic of $D$ whose image contains $P$ and $Q$.
\item For every complex geodesic $\varphi:\D\to D$ there is a holomorphic map $\pi:D\to\D$ such that $\pi\circ\varphi$ is the identity of $\D$.
\end{concl}
\end{result}

Lempert \cite{L} proved (1) for strongly convex domains with smooth boundary. The general case is due to Royden and Wong; see \cite{RWK} and \cite[Theorem~2.6.19]{A89}. If $\varphi$ is a complex geodesic with $\varphi(a)=P$ and $\varphi(b)=Q$, then $\varphi$ maps the geodesic segment of $\D$ joining $a$ to $b$ onto a geodesic segment joining $P$ to $Q$. In general, there may be other geodesic segments with the same endpoints, and our statements about geodesic segments refer to all of them.

The next result allows us to restrict our attention to maps with compactly divergent iterates. Several authors have contributed to it, and we refer to \cite{AR} for its history. For holomorphic maps, see also \cite[Theorem~2.4.20]{A89}.

\begin{result}[see {\cite[Theorem~4]{AR}}]\label{res:divergence}
Let $D\subset\C^N$ be a bounded convex domain, and let $T:D\to D$ be a $k_D$-nonexpansive map without fixed points. Then the sequence $(T^n)$ is compactly divergent.
\end{result}

\subsection{The Gromov product}
Let $D\subset\C^N$ be a bounded domain with pole $o\in D$. The \emph{Gromov product} of two points $P,Q\in D$ is
\[
\gp{P}{Q}:=\tfrac12\big(d(P)+d(Q)-k_D(P,Q)\big).
\]
The following lemma shows that it is a lower bound for the distance from $o$ to every geodesic segment joining $P$ to $Q$, and that this bound improves as one moves along the segment toward its endpoints.

\begin{lemma}\label{lem:clock}
Let $D\subset\C^N$ be a bounded domain with pole $o$ such that $(D,k_D)$ is a proper geodesic metric space and $k_D$ induces the Euclidean topology on $D$. Let $P,Q\in D$, and put $m:=\gp{P}{Q}$.
\begin{concl}
\item We have $0\le m\le\min\{d(P),d(Q)\}$.
\item After a translation of the parameter, every geodesic segment joining $P$ to $Q$ has the form
\begin{equation}\label{eq:clock}
\gamma:[-d(P)+m,\,d(Q)-m]\to D,\qquad d(\gamma(t))\ge m+|t|,
\end{equation}
where $\gamma(-d(P)+m)=P$ and $\gamma(d(Q)-m)=Q$.
\item If $\gamma$ is as in \eqref{eq:clock}, then $d(P)-k_D(P,\gamma(0))=m=d(Q)-k_D(Q,\gamma(0))$.
\end{concl}
\end{lemma}

\begin{proof}
Part (1) follows from the inequalities $|d(P)-d(Q)|\le k_D(P,Q)\le d(P)+d(Q)$. The interval in \eqref{eq:clock} has length $d(P)+d(Q)-2m=k_D(P,Q)$, and so it can be used as the parameter interval of any geodesic segment $\gamma$ joining $P$ to $Q$. By (1), it contains $0$. For every $t$ in this interval, we have $k_D(P,\gamma(t))=d(P)-m+t$ and $k_D(Q,\gamma(t))=d(Q)-m-t$. With $t=0$, this gives (3). Moreover,
\[
d(\gamma(t))\ge d(P)-k_D(P,\gamma(t))=m-t\qquad\text{and}\qquad d(\gamma(t))\ge d(Q)-k_D(Q,\gamma(t))=m+t,
\]
and this proves (2).
\end{proof}

Let $D$ be as in Lemma~\ref{lem:clock}, and let $(P_j)$ and $(Q_j)$ be sequences in $D$ converging to distinct points of $\partial D$. If $D$ is visible, then the Gromov products $\gp{P_j}{Q_j}$ are bounded. Indeed, if $\gp{P_j}{Q_j}\to\infty$ along a subsequence, then by Lemma~\ref{lem:clock}(2) the corresponding geodesic segments joining $P_j$ to $Q_j$ leave every compact subset of $D$, which contradicts Definition~\ref{def:visible}. Conversely, $D$ is visible if $\gp{P_j}{Q_j}$ is bounded for all such sequences; see \cite[Proposition~2.5]{BNT}.

In a convex domain, large Gromov products force the boundary to contain segments. The following lemma is contained in the proof of \cite[Theorem~1]{NSa}, which uses the convexity of the balls of $k_D$ and a result from \cite{HW}. In \cite[Lemma~3]{N}, Nikolov proved a stronger statement, in which real segments are replaced by complex lines. We include a short proof.

\begin{lemma}\label{lem:segment}
Let $D\subset\C^N$ be a bounded convex domain, and let $(P_j)$ and $(Q_j)$ be sequences in $D$ converging to distinct points $p,q\in\partial D$, respectively. Suppose that $\gp{P_j}{Q_j}\to\infty$. Then there is a point $r\in\partial D$ such that the segments $[p,r]$ and $[q,r]$ are contained in $\partial D$.
\end{lemma}

\begin{proof}
For every $j$, let $\gamma_j$ be a geodesic segment joining $P_j$ to $Q_j$ with the parametrization \eqref{eq:clock}. Put $m_j:=\gp{P_j}{Q_j}$ and $R_j:=\gamma_j(0)$. By Lemma~\ref{lem:clock}(2), $d(R_j)\ge m_j\to\infty$. Therefore, after passing to a subsequence, $R_j$ converges to a point $r\in\partial D$.

Let $(A_j)$ be one of the sequences $(P_j)$ and $(Q_j)$, and let $a$ be its limit. We show that $[a,r]\subset\partial D$. By convexity, $X\mapsto\frac12(A_j+X)$ is a holomorphic self-map of $D$, and it fixes $A_j$. In particular, it does not increase the distance from $A_j$. By Lemma~\ref{lem:clock}(3), this gives
\[
d\big(\tfrac12(A_j+R_j)\big)\ge d(A_j)-k_D\big(A_j,\tfrac12(A_j+R_j)\big)\ge d(A_j)-k_D(A_j,R_j)=m_j\to\infty,
\]
and therefore $\frac12(a+r)\in\partial D$. Since $D$ is convex, there is a real supporting hyperplane of $D$ at this point. The points $a$ and $r$ belong to $\overline D$, which lies on one side of the hyperplane. As their midpoint lies on the hyperplane, so do $a$ and $r$, and hence also $[a,r]$. This segment is contained in $\overline D$, and the hyperplane does not intersect $D$. Therefore, $[a,r]\subset\partial D$.
\end{proof}

\subsection{A criterion for the convergence of iterates}
Horospheres are related to the Gromov product in the following way. Let $\Y=(Y_j)$ be a sequence in $D$ converging to a point of $\partial D$, let $R>0$, and let $P\in E_R(\Y)$. By \eqref{eq:horosphere}, $k_D(P,Y_j)-d(Y_j)<\frac12\log R$ for all sufficiently large $j$, and this inequality is equivalent to
\begin{equation}\label{eq:threshold}
\gp{P}{Y_j}>\tfrac12d(P)-\tfrac14\log R .
\end{equation}
Thus, if $P\in E_R(\Y)$ is far from $o$, then $P$ and $Y_j$ have a large Gromov product for all sufficiently large $j$. How large $j$ has to be may depend on $P$.

The following proposition shows that the iterates of a nonexpansive map and the geodesic rays of $D$ converge if the contact sets of admissible sequences contain at most one point. The argument with record points goes back to Karlsson \cite{K}; cf.\ \cite[Section~4]{BO}. For other criteria in terms of horospheres, see \cite{HW,CM}.

\begin{proposition}\label{prop:test}
Let $D$ be as in Lemma~\ref{lem:clock}. Suppose that $\tr E_R(\Y)\subset\{p\}$ whenever $p\in\partial D$, $\Y$ is an admissible sequence in $D$ converging to $p$, and $R>0$. Then the following hold.
\begin{concl}
\item If $T:D\to D$ is a $k_D$-nonexpansive map such that $(T^n)$ is compactly divergent, then there is a point $p\in\partial D$ such that $T^n\to p$ uniformly on compact subsets of $D$.
\item Every geodesic ray of $D$ lands at a point of $\partial D$.
\end{concl}
\end{proposition}

\begin{proof}
(1) Put $X_n:=T^n(o)$ for $n\ge0$. Closed balls of $k_D$ are compact, and hence $d(X_n)\to\infty$ because $(T^n)$ is compactly divergent. Therefore, there are infinitely many record points: we can choose $n_1<n_2<\cdots$ such that $d(X_{n_j})=\max_{0\le l\le n_j}d(X_l)$ for every $j$. Put $Y_j:=X_{n_j}$. Since $D$ is bounded and $d(Y_j)\to\infty$, we may assume, after passing to a subsequence, that $(Y_j)$ converges to a point $p\in\partial D$. Let $\Y:=(Y_j)$.

We first compare the iterates of an arbitrary point $P\in D$ with $\Y$. Fix $n\ge0$. If $n_j\ge n$, then $Y_j=T^n(X_{n_j-n})$, and we get
\begin{equation}\label{eq:record}
\begin{aligned}
k_D(T^n(P),Y_j)&\le k_D(P,X_{n_j-n})\\
&\le d(P)+d(X_{n_j-n})\le d(P)+d(Y_j),
\end{aligned}
\end{equation}
where the last inequality holds since $Y_j$ is a record point. Now let $j\to\infty$ while $n$ remains fixed. For $P=o$, we see that every point $X_n$ of the orbit, and in particular every $Y_i$, belongs to $E_S(\Y)$ for each $S>1$; we need $S>1$ because the inequality in \eqref{eq:horosphere} is strict. Hence $\Y$ is admissible, and by hypothesis $\tr E_R(\Y)\subset\{p\}$ for every $R>0$.

Let $K\subset D$ be compact, and choose $R>0$ such that $\frac12\log R>\sup_{P\in K}d(P)$. By \eqref{eq:record}, $T^n(K)\subset E_R(\Y)$ for every $n\ge0$. Suppose that $(T^n)$ does not converge to $p$ uniformly on $K$. Then there are $m_i\to\infty$ and $P_i\in K$ such that the points $T^{m_i}(P_i)$ stay outside a neighborhood of $p$. After passing to a subsequence, they converge to a point $q\ne p$, and $q\in\partial D$ since $(T^n)$ is compactly divergent. Thus $q\in\tr E_R(\Y)$, which is a contradiction. As $p$ does not depend on $K$, this proves (1).

(2) Let $\sigma$ be a geodesic ray of $D$. Since $d(\sigma(t))\ge t-d(\sigma(0))$, all limit points of $\sigma(t)$ as $t\to\infty$ belong to $\partial D$. Let $p$ be one of them, choose $t_j\to\infty$ such that $\sigma(t_j)\to p$, and put $Y_j:=\sigma(t_j)$ and $\Y:=(Y_j)$. For $t\ge0$ and $t_j\ge t$, we have
\[
k_D(\sigma(t),Y_j)-d(Y_j)\le(t_j-t)-\big(t_j-d(\sigma(0))\big)=d(\sigma(0))-t .
\]
Hence the whole ray is contained in $E_S(\Y)$ if $\frac12\log S>d(\sigma(0))$. In particular, $\Y$ is admissible, and by hypothesis $\tr E_S(\Y)\subset\{p\}$. Since every limit point of $\sigma(t)$ as $t\to\infty$ belongs to $\tr E_S(\Y)$, we conclude that $\sigma(t)\to p$.
\end{proof}

In a visible domain, the hypothesis of Proposition~\ref{prop:test} is satisfied even by sequences which are not admissible.

\begin{proposition}\label{prop:visible}
Let $D$ be as in Lemma~\ref{lem:clock}, and suppose that $D$ is visible. Let $\Y$ be a sequence in $D$ converging to a point $p\in\partial D$. Then $\tr E_R(\Y)\subset\{p\}$ for every $R>0$.
\end{proposition}

\begin{proof}
Let $q\in\tr E_R(\Y)$, and choose points $Q_i\in E_R(\Y)$ converging to $q$. Then $d(Q_i)\to\infty$. By \eqref{eq:threshold}, we can choose $j_1<j_2<\cdots$ such that
\begin{equation}\label{eq:diag}
\gp{Q_i}{Y_{j_i}}>\tfrac12d(Q_i)-\tfrac14\log R\longrightarrow\infty .
\end{equation}
Since $Q_i\to q$ and $Y_{j_i}\to p$, and since the Gromov products are bounded in a visible domain if the two limits are distinct, we get $q=p$.
\end{proof}

By Result~\ref{res:divergence} and Propositions~\ref{prop:test} and~\ref{prop:visible}, every visible bounded convex domain has the Denjoy--Wolff property, and all of its geodesic rays land. The first assertion is known; cf.\ \cite[Theorem~1.8]{BM}, where visibility is defined by means of almost-geodesics, and \cite[Section~4]{BO}. Proposition~\ref{prop:test} also contains the implication in \cite[Conjecture~4.8]{BO} which was proved by Bracci and \"Okten. Indeed, if $\Y$ is an admissible sequence converging to $p$, then $p\in\tr E_R(\Y)$ for all large $R$. Consequently, if all contact sets consist of a single point, then the hypothesis of Proposition~\ref{prop:test} is satisfied.

\section{The domain}\label{sec:domain}

We now return to the domain $\Om$. In this section, we prove the assertions of Theorem~\ref{thm:main} about its boundary, and we show that two sequences in $\Om$ with distinct limits can have unbounded Gromov products only if both limits belong to $F$.

Let $N\ge2$. From now on, $G$, $h$, $\eps$, $\rho$ and $\Om$ are as in \eqref{eq:profiles} and \eqref{eq:domain}, and $F=[-1,1]\times\{0\}$. For $P=(z,w)\in\C\times\C^{N-1}$ we write
\[
Z(P):=z,\qquad W(P):=w,\qquad u(P):=\re w_1 ,
\]
and we continue to use the abbreviations $y=\im z$ and $u=\re w_1$. We write $k$ for $k_\Om$. The distance $d(P)=k(o,P)$, the Gromov product and the sets $E_R(\Y)$ refer to the pole $o=(0,e_1/2)$. Finally, $D^2\rho(P)[V,V]$ is the value of the real Hessian of $\rho$ at $P$ in the direction of $V\in\C^N$.

\begin{lemma}\label{lem:convex}
Let $\rho$ and $\Om$ be given by \eqref{eq:domain}. Then the following hold.
\begin{concl}
\item If $\rho(z,w)\le0$, then $|z|<2$ and $\norm{w}^2\le u\le1$.
\item If $P=(z,w)\in\C^N$ with $|z|<2$ and $V=(a,b)\in\C\times\C^{N-1}$, then
\begin{equation}\label{eq:hess}
D^2\rho(P)[V,V]\ge\norm{b}^2+\eps h(u)|a|^2 .
\end{equation}
\item $\Om$ is a bounded convex domain with $C^\infty$-smooth boundary $\partial\Om=\{\rho=0\}$.
\item $F$ is the set of all $P\in\partial\Om$ with $u(P)=0$, and $\partial\Om$ is strongly convex at every point of $\partial\Om\setminus F$.
\item Every non-degenerate real segment which is contained in $\partial\Om$ is contained in $F$.
\item $\partial\Om$ contains no non-constant analytic disc.
\end{concl}
\end{lemma}

\begin{proof}
(1) All terms of $\rho$ except $-u$ are non-negative. Hence, if $\rho(z,w)\le0$, then $\norm{w}^2\le u\le|w_1|\le\norm{w}$. This gives $0\le u\le1$ and $u-\norm{w}^2\le u-u^2\le\frac14$, and therefore $G(|z|^2-1)\le\frac14$. On the other hand,
\[
G(3)\ge\int_1^3\exp(-r^{-1/4})\,dr\ge2\exp(-1)>\tfrac14 .
\]
Since $G$ is non-decreasing, we get $|z|^2-1<3$, i.e., $|z|<2$.

(2) The function $G$ is convex and non-decreasing, and $y^2-u$ and $|z|^2-1$ are convex functions on $\C^N$. Therefore, the two terms of $\rho$ which contain $G$ are convex, and it suffices to consider $\norm{w}^2+\eps h(u)|z|^2$. The Hessian of $h(u)|z|^2$ need not be non-negative, but $\eps$ is so small that this is compensated by the Hessian of $\norm{w}^2$. To see this, let first $u>0$. Since $t^ne^{-t}$ has its maximum on $(0,\infty)$ at $t=n$, we obtain, with $t=1/u$ and $n\in\{3,4\}$,
\[
(h')^2/h=u^{-4}e^{-1/u}<5,\qquad h''=(u^{-4}-2u^{-3})e^{-1/u}>-3 ,
\]
where $h$ and its derivatives are evaluated at $u$. Put $v:=\re b_1$; this is the derivative of $u$ in the direction of $V$. Then
\begin{align*}
D^2\big(h(u)|z|^2\big)[V,V]&=2h|a|^2+4h'v\re(\bar za)+h''v^2|z|^2\\
&\ge h|a|^2+\big(h''-4(h')^2/h\big)|z|^2v^2\\
&\ge h|a|^2-23|z|^2v^2,
\end{align*}
where we have used $4|h'vza|\le h|a|^2+4(h')^2|z|^2v^2/h$ in the second line. If $u\le0$, then $h$, $h'$ and $h''$ vanish at $u$, and the last lower bound is trivial. Since $|z|<2$ and $|v|\le\norm{b}$, it is at least $h|a|^2-92\norm{b}^2$. The Hessian of $\norm{w}^2$ contributes $2\norm{b}^2$, and $2-92\eps>1$. This proves \eqref{eq:hess}.

(3) By (2), $\rho$ is convex on the cylinder $\{|z|<2\}$, and by (1) this cylinder contains the set $\{\rho\le0\}$. Thus $\Om$ is convex and bounded. It is not empty, because $\rho(o)=\frac14-\frac12=-\frac14$. If $\rho(P)=0$ and the gradient of $\rho$ vanished at $P$, then the convex function $\rho$ would have a minimum at $P$, in contradiction to $\rho(o)<0$. Therefore, the gradient of $\rho$ does not vanish on $\{\rho=0\}$. It follows that $\partial\Om=\{\rho=0\}$, and that $\partial\Om$ is $C^\infty$-smooth.

(4) Let $P=(z,w)\in\partial\Om$. If $u(P)=0$, then $w=0$ by (1), and $0=\rho(P)=G(y^2)+G(|z|^2-1)$. Since $G>0$ on $(0,\infty)$, we get $y=0$ and $|z|\le1$, i.e., $P\in F$. Conversely, $\rho$ and $u$ vanish on $F$. If $P\notin F$, then it follows that $u(P)>0$, and the real Hessian of $\rho$ at $P$ is positive definite by (2). Thus $\partial\Om$ is strongly convex at $P$.

(5) Let $[P,Q]\subset\partial\Om$ with $P\ne Q$, and put $V=(a,b):=Q-P$. The function $t\mapsto\rho(P+tV)$ vanishes on $[0,1]$, and so does its second derivative. By (2), $b=0$ and $h(u)|a|^2=0$ at every point of $[P,Q]$. As $V\neq0$, we have $a\ne0$, and hence $h(u)=0$, i.e., $u\le0$, along the segment. Now (1) gives $u=0$, and $[P,Q]\subset F$ by (4).

(6) Let $f=(f_z,f_w):\D\to\C^N$ be a holomorphic map with $f(\D)\subset\partial\Om$. Then $\rho\circ f=0$. Since $f$ is harmonic, the first derivatives of $\rho$ do not contribute to the Laplacian of $\rho\circ f$, and (2) gives
\[
0=\Delta(\rho\circ f)=D^2\rho(f)[f',f']+D^2\rho(f)[if',if']\ge2\norm{f_w'}^2+2\eps h(u\circ f)|f_z'|^2 .
\]
It follows that $f_w$ is constant, and so is $u\circ f$. If $u\circ f>0$, then also $f_z'=0$, and $f$ is constant. If $u\circ f=0$, then $f(\D)\subset F$ by (4). In this case the holomorphic function $f_z$ is real-valued, and hence constant.
\end{proof}

\begin{lemma}\label{lem:localize}
Let $(P_j)$ and $(Q_j)$ be sequences in $\Om$ converging to distinct points $p,q\in\partial\Om$, respectively. Suppose that $\gp{P_j}{Q_j}\to\infty$. Then $p,q\in F$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:segment}, there is $r\in\partial\Om$ such that $[p,r]$ and $[q,r]$ are contained in $\partial\Om$. By Lemma~\ref{lem:convex}(5), each of these segments is contained in $F$ if it is non-degenerate. Since $p\ne q$, at least one of them is non-degenerate, and so $r\in F$. If the other one is degenerate, then its endpoints are equal to $r$. In all cases, we get $p,q\in F$.
\end{proof}

\section{Displacement estimates}\label{sec:displacement}

In this section, we estimate how far apart two points of $\Om$ can be in terms of their Gromov product. By Result~\ref{res:geodesics}, the two points can be joined by a geodesic segment which is contained in a complex geodesic. The velocity of such a segment at a point $P$ is the derivative of a holomorphic disc in $\Om$ centered at $P$. We estimate such derivatives in terms of $d(P)$ and $u(P)$, and then integrate along the segment. To begin with, we compare $\rho$ and $d$ with the Euclidean distance from $P$ to $\partial\Om$, which we denote by $\delta(P)$.

\begin{lemma}\label{lem:balls}
There is a constant $C>0$, depending only on $\Om$ and $o$, such that
\begin{equation}\label{eq:depth}
-\rho(P)\le C\delta(P)\qquad\text{and}\qquad\delta(P)\le Ce^{-2d(P)}
\end{equation}
for every $P\in\Om$.
\end{lemma}

\begin{proof}
For $\zeta\in\partial\Om$, let $\nu_\zeta$ be the inward unit normal to $\partial\Om$ at $\zeta$. We first show that there is $r>0$ such that, for every $\zeta\in\partial\Om$, the Euclidean ball with center $\zeta+r\nu_\zeta$ and radius $r$ is contained in $\Om$. Let $g>0$ be the minimum of $\norm{\nabla\rho}$ on $\partial\Om$, and let $L$ be an upper bound for the norm of the real Hessian of $\rho$ at all points whose distance from $\partial\Om$ is at most $1$. Choose $r\in(0,1/2)$ such that $rL<g$. If $\zeta+V$ belongs to the ball, then $\norm{V}^2<2r\re\langle V,\nu_\zeta\rangle$. Since $\rho(\zeta)=0$ and $\nabla\rho(\zeta)=-\norm{\nabla\rho(\zeta)}\nu_\zeta$, Taylor's formula gives
\[
\rho(\zeta+V)\le-g\re\langle V,\nu_\zeta\rangle+\tfrac12L\norm{V}^2\le(rL-g)\re\langle V,\nu_\zeta\rangle<0 ,
\]
i.e., $\zeta+V\in\Om$.

Now let $P\in\Om$, put $\delta:=\delta(P)$, and choose $\zeta\in\partial\Om$ with $\norm{P-\zeta}=\delta$. As $\rho(\zeta)=0$ and $\nabla\rho$ is bounded on $\overline\Om$, we have $-\rho(P)\le C\delta$. To prove the second inequality, suppose first that $\delta<r$. Since $\zeta$ is a boundary point closest to $P$, we have $P=\zeta+\delta\nu_\zeta$. We claim that
\begin{equation}\label{eq:normalbounds}
\tfrac12\log\frac{\delta(o)}{\delta}\le d(P)\le C+\tfrac12\log\frac{2r-\delta}{\delta} .
\end{equation}
For the upper bound, we use the normal disc $\{\zeta+\lambda\nu_\zeta:\lambda\in B(r;r)\}$, which is contained in the ball above and hence in $\Om$. It follows that the distance from $P$ to the center of the ball is at most
\[
k_{B(r;r)}(\delta,r)=\atanh\frac{r-\delta}{r}=\tfrac12\log\frac{2r-\delta}{\delta}.
\]
The centers $\zeta+r\nu_\zeta$, $\zeta\in\partial\Om$, form a compact subset of $\Om$, and so their distances from $o$ are bounded by a constant. This proves the upper bound. For the lower bound, we use that $\Om$ is convex: the map $X\mapsto\langle X-\zeta,\nu_\zeta\rangle$ sends $\Om$ into the right half-plane. It sends $P$ to $\delta$, and $o$ to a point whose real part is at least $\delta(o)$. In the right half-plane, the Kobayashi distance of two points is at least one half of the absolute difference of the logarithms of their real parts, and the lower bound follows.

By the upper bound in \eqref{eq:normalbounds}, $\delta(P)\le Ce^{-2d(P)}$ if $\delta(P)<r$. The set of the points $P\in\Om$ with $\delta(P)\ge r$ is compact, and both $\delta$ and $d$ are bounded on it. Hence, after increasing $C$, the inequality holds for all $P\in\Om$.
\end{proof}

The bounds in \eqref{eq:normalbounds} also show that every sequential horosphere in $\Om$ touches the boundary at the limit point of its defining sequence.

\begin{lemma}\label{lem:center}
Let $\Y$ be a sequence in $\Om$ converging to a point $p\in\partial\Om$. Then $p\in\tr E_R(\Y)$ for every $R>0$.
\end{lemma}

\begin{proof}
We use the notation of the preceding proof. Let $\Y=(Y_j)$, and put $\delta_j:=\delta(Y_j)$. For large $j$, we have $\delta_j<r$, and we can write $Y_j=\zeta_j+\delta_j\nu_{\zeta_j}$, where $\zeta_j$ is a boundary point closest to $Y_j$. Since $\norm{\zeta_j-p}\le\delta_j+\norm{Y_j-p}$, we have $\zeta_j\to p$.

We show that the points $P_t:=p+t\nu_p$ belong to $E_R(\Y)$ if $t>0$ is small. Fix $t\in(0,r)$, and put $P_{j,t}:=\zeta_j+t\nu_{\zeta_j}$. Then $P_{j,t}\to P_t\in\Om$, and hence $k(P_t,P_{j,t})\to0$ as $j\to\infty$. If $\delta_j<t$, then $Y_j$ and $P_{j,t}$ belong to the normal disc at $\zeta_j$, and we get
\[
k(P_{j,t},Y_j)\le k_{B(r;r)}(t,\delta_j)=\tfrac12\log\frac{t(2r-\delta_j)}{\delta_j(2r-t)} .
\]
We subtract the lower bound for $d(Y_j)$ in \eqref{eq:normalbounds} and let $j\to\infty$. This gives
\[
\limsup_{j\to\infty}\big[k(P_t,Y_j)-d(Y_j)\big]\le\tfrac12\log\frac{2rt}{\delta(o)(2r-t)} .
\]
The right-hand side tends to $-\infty$ as $t\to0$. Hence, for given $R>0$, it is smaller than $\frac12\log R$ for all sufficiently small $t>0$, and then $P_t\in E_R(\Y)$. Since $P_t\to p$ as $t\to0$, the lemma is proved.
\end{proof}

We now estimate the derivatives of holomorphic discs in $\Om$. Note that $0<u\le1$ on $\Om$ by Lemma~\ref{lem:convex}(1) and \eqref{eq:domain}.

\begin{lemma}\label{lem:speed}
There is a constant $C>0$, depending only on $\Om$ and $o$, with the following property. Let $f=(f_z,f_w):\D\to\Om$ be a holomorphic map, put $P:=f(0)$, and let $f'(0)=(a,b)\in\C\times\C^{N-1}$. Then
\begin{equation}\label{eq:speeds}
\norm{b}\le Ce^{-d(P)}\qquad\text{and}\qquad|a|\le\frac{C}{(1+\log(1/u(P)))^2} .
\end{equation}
\end{lemma}

\begin{proof}
The first estimate follows from the strong convexity of $\rho$ in the $w$-direction. By \eqref{eq:hess}, the function $\rho-\frac12\norm{w}^2$ is convex on $\{|z|<2\}$. For $0<r<1$, let $\langle\cdot\rangle_r$ denote the mean value over the circle with center $0$ and radius $r$. Then $\langle f\rangle_r=P$, and we get
\[
r^2\norm{b}^2\le\big\langle\norm{f_w-W(P)}^2\big\rangle_r=\big\langle\norm{f_w}^2\big\rangle_r-\norm{W(P)}^2\le2\big(\langle\rho\circ f\rangle_r-\rho(P)\big)\le-2\rho(P) .
\]
Here the first inequality holds because $rb$ is a Fourier coefficient of the restriction of $f_w$ to the circle, the second one is Jensen's inequality for $\rho-\frac12\norm{w}^2$, and the last one holds because $\rho\circ f<0$. Now let $r\to1$ and use \eqref{eq:depth}.

For the second estimate, we first show that
\begin{equation}\label{eq:strip}
|\im z|\le\frac{C}{(1+\log(1/u))^2}\qquad\text{for every }(z,w)\in\Om .
\end{equation}
Put $\tau:=y^2-u$. If $\tau>0$, then \eqref{eq:domain} gives
\[
u>G(\tau)\ge\int_{\tau/2}^{\tau}\exp(-r^{-1/4})\,dr\ge\frac{\tau}{2}\exp\bigl(-(2/\tau)^{1/4}\bigr) .
\]
In particular, the positive part of $\tau$ tends to zero as $u\to0$. For small $\tau>0$, we get
\[
\log(1/u)\le\log(2/\tau)+(2/\tau)^{1/4}\le C\tau^{-1/4} .
\]
This gives $\max\{\tau,0\}\le C(\log(1/u))^{-4}$ for small $u$, and since $y^2\le u+\max\{\tau,0\}$, the estimate \eqref{eq:strip} holds for small $u$. For the other values of $u$, it follows from the boundedness of $\Om$.

The function $u\circ f$ is harmonic and positive, and so $u\circ f\le3u(P)$ on $\{|\zeta|\le1/2\}$ by Harnack's inequality. The right-hand side of \eqref{eq:strip} increases with $u$. Therefore, after increasing $C$, we have
\[
|\im f_z(\zeta)|\le\frac{C}{(1+\log(1/u(P)))^2}\qquad\text{for }|\zeta|\le\tfrac12 .
\]
Since $|a|=|\nabla(\im f_z)(0)|$, the second estimate in \eqref{eq:speeds} follows from the interior gradient estimate for harmonic functions.
\end{proof}

The exponent $2$ in \eqref{eq:strip} and \eqref{eq:speeds} comes from the exponent $1/4$ in the definition of $G$. In the next proposition, we use that it is greater than $1$: if $u$ decays exponentially along a geodesic segment, then the speed of the $z$-coordinate is bounded by an integrable function.

\begin{proposition}\label{prop:estimates}
Let $\Om$ be as in Theorem~\ref{thm:main}, with pole $o=(0,e_1/2)$.
\begin{concl}
\item There is a constant $C>0$, depending only on $\Om$ and $o$, such that, for all $P,Q\in\Om$,
\begin{equation}\label{eq:w}
\norm{W(P)-W(Q)}\le C\exp\bigl(-\gp{P}{Q}\bigr) .
\end{equation}
\item For all $A,\beta>0$ there is a constant $C_{A,\beta}>0$, depending only on $A$, $\beta$, $\Om$ and $o$, with the following property. If $P,Q\in\Om$ satisfy
\begin{equation}\label{eq:cone}
\norm{W(H)}\le Ae^{-\beta d(H)}\qquad\text{for }H=P\text{ and }H=Q,
\end{equation}
then
\begin{equation}\label{eq:z}
|Z(P)-Z(Q)|\le\frac{C_{A,\beta}}{1+\gp{P}{Q}} .
\end{equation}
\end{concl}
\end{proposition}

\begin{proof}
We may assume that $P\ne Q$. Put $m:=\gp{P}{Q}$. By Result~\ref{res:geodesics}(1), there is a complex geodesic $\varphi$ of $\Om$ whose image contains $P$ and $Q$. Composing $\varphi$ with an automorphism of $\D$, we may assume that $P$ and $Q$ are the images of points of the interval $(-1,1)$. After a further automorphism, we obtain a geodesic segment $\gamma(t)=\varphi(\tanh t)$ joining $P$ to $Q$ which is parametrized as in \eqref{eq:clock}. For every $t$ in its parameter interval, $\gamma'(t)$ is the derivative at $0$ of the holomorphic disc
\[
\zeta\mapsto\varphi\Big(\frac{\zeta+\tanh t}{1+\zeta\tanh t}\Big),
\]
which is centered at $\gamma(t)$. Therefore, we can apply Lemma~\ref{lem:speed} at every point of $\gamma$. This single segment is all that we need, because we only want to estimate the distance of its endpoints.

By \eqref{eq:speeds} and \eqref{eq:clock}, $\norm{(W\circ\gamma)'(t)}\le Ce^{-m-|t|}$. Integrating over the parameter interval, we get \eqref{eq:w}.

Suppose now that \eqref{eq:cone} holds. We first show that $W$ is small along the whole segment. Let $t$ be a point of the parameter interval. If $t\le0$, put $H:=P$, and if $t>0$, put $H:=Q$. Integrating the speed of $W\circ\gamma$ between $\gamma(t)$ and $H$, and using \eqref{eq:clock}, we obtain
\[
\norm{W(\gamma(t))-W(H)}\le Ce^{-m-|t|}\qquad\text{and}\qquad d(H)\ge m+|t| .
\]
Put $\beta_0:=\min\{1,\beta\}$. Together with \eqref{eq:cone}, this gives
\begin{equation}\label{eq:transfer}
0<u(\gamma(t))\le\norm{W(\gamma(t))}\le(C+A)e^{-\beta_0(m+|t|)} .
\end{equation}
By \eqref{eq:transfer}, $\log(1/u(\gamma(t)))\ge\frac12\beta_0(m+|t|)$ if $m+|t|$ is large enough, depending on $A$ and $\beta$, and then \eqref{eq:speeds} yields
\[
|(Z\circ\gamma)'(t)|\le\frac{C_{A,\beta}}{(1+m+|t|)^2} .
\]
For the remaining values of $t$, the quantity $m+|t|$ is bounded, and the same inequality follows from the bound $|(Z\circ\gamma)'(t)|\le C$ in \eqref{eq:speeds}. The integral of $(1+m+|t|)^{-2}$ over $\R$ is equal to $2/(1+m)$, and this proves \eqref{eq:z}.
\end{proof}

\section{Contact sets of sequential horospheres}\label{sec:contact}

Let $\Y=(Y_j)$ be a sequence in $\Om$ converging to a point $p\in\partial\Om$. By Lemma~\ref{lem:center}, its contact sets contain $p$. In this section, we find conditions under which they contain no other point. By \eqref{eq:threshold}, a point $P\in E_R(\Y)$ which is far from $o$ has a large Gromov product with $Y_j$ for all large $j$. By Proposition~\ref{prop:estimates}, $P$ is then close to $Y_j$, provided that both points satisfy \eqref{eq:cone}. We shall see that for $P$ this condition follows from \eqref{eq:w} if $p\in F$.

\begin{proposition}\label{prop:trace}
There is a constant $C>0$, depending only on $\Om$ and $o$, with the following properties. Let $\Y=(Y_j)$ be a sequence in $\Om$ converging to a point $p\in\partial\Om$, and let $R>0$.
\begin{concl}
\item If $p\notin F$, then $\tr E_R(\Y)=\{p\}$.
\item If $p\in F$, then $\tr E_R(\Y)\subset F$, and for every $P\in E_R(\Y)$,
\begin{equation}\label{eq:inside}
\norm{W(P)}\le CR^{1/4}\exp(-d(P)/2) .
\end{equation}
\item If $p\in F$ and there are $A,\beta>0$ such that $\norm{W(Y_j)}\le Ae^{-\beta d(Y_j)}$ for infinitely many $j$, then $\tr E_R(\Y)=\{p\}$.
\end{concl}
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:center}, $p\in\tr E_R(\Y)$. Suppose that $\tr E_R(\Y)$ contains a point $q\ne p$, and choose $Q_i\in E_R(\Y)$ with $Q_i\to q$. As in \eqref{eq:diag}, we find $j_1<j_2<\cdots$ such that $\gp{Q_i}{Y_{j_i}}\to\infty$. By Lemma~\ref{lem:localize}, $p$ and $q$ belong to $F$. This proves (1) and the inclusion in (2).

Let $p\in F$, and fix $P\in E_R(\Y)$. For all sufficiently large $j$, \eqref{eq:threshold} and \eqref{eq:w} give
\[
\norm{W(P)-W(Y_j)}\le C\exp\bigl(-\gp{P}{Y_j}\bigr)\le CR^{1/4}\exp(-d(P)/2) .
\]
We let $j\to\infty$. Since $W(Y_j)\to W(p)=0$, we obtain \eqref{eq:inside}.

It remains to prove (3). Let $(Y_{j_l})$ be a subsequence of $\Y$ with $\norm{W(Y_{j_l})}\le Ae^{-\beta d(Y_{j_l})}$ for every $l$, and let again $P\in E_R(\Y)$ be fixed. By \eqref{eq:inside}, the points $P$ and $Y_{j_l}$ satisfy \eqref{eq:cone} with the constants $\max\{CR^{1/4},A\}$ and $\min\{1/2,\beta\}$ in place of $A$ and $\beta$. These constants do not depend on $P$ and $l$. Since Gromov products are non-negative, \eqref{eq:z} and \eqref{eq:threshold} give a bound for $|Z(P)-Z(Y_{j_l})|$ for all large $l$, and for $l\to\infty$ we obtain
\[
|Z(P)-Z(p)|\le\frac{C_{R,A,\beta}}{1+\max\{0,\,d(P)/2-(\log R)/4\}} .
\]
This holds for every $P\in E_R(\Y)$. Now let $P\in E_R(\Y)$ tend to a point of $\partial\Om$. Then $d(P)\to\infty$, and the last estimate and \eqref{eq:inside} show that $Z(P)\to Z(p)$ and $W(P)\to0=W(p)$. Thus $P\to p$, and (3) is proved.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:contact}\textup{(1)}]
Let $\Y=(Y_j)$ be an admissible sequence converging to $p\in\partial\Om$. By Proposition~\ref{prop:trace}(1), we may assume that $p\in F$. Since $\Y$ is admissible, there is $S>0$ such that infinitely many of the points $Y_j$ belong to $E_S(\Y)$. We apply \eqref{eq:inside} to these points, with $S$ in place of $R$, and get $\norm{W(Y_j)}\le CS^{1/4}\exp(-d(Y_j)/2)$ for infinitely many $j$, where $C$ does not depend on $j$. Hence the hypothesis of Proposition~\ref{prop:trace}(3) is satisfied with $A=CS^{1/4}$ and $\beta=1/2$. As this hypothesis does not involve $R$, we get $\tr E_R(\Y)=\{p\}$ for every $R>0$, and not only for $R=S$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(2)} and \textup{(3)}]
By Theorem~\ref{thm:contact}(1), $\Om$ satisfies the hypothesis of Proposition~\ref{prop:test}. Thus (3) follows from Proposition~\ref{prop:test}(2). Let $T:\Om\to\Om$ be a $k_\Om$-nonexpansive map without fixed points. By Result~\ref{res:divergence}, the sequence $(T^n)$ is compactly divergent, and (2) follows from Proposition~\ref{prop:test}(1).
\end{proof}

We close this section with a consequence for geodesic rays and complex geodesics. Let $D$ be as in Lemma~\ref{lem:clock}, and let $\sigma$ be a geodesic ray of $D$. For every $P\in D$, the function $t\mapsto k_D(P,\sigma(t))-t$ is non-increasing and bounded below by $-k_D(P,\sigma(0))$. Hence the limit
\[
b_\sigma(P):=\lim_{t\to\infty}\big(k_D(P,\sigma(t))-t\big)
\]
exists. The function $b_\sigma$ is called the \emph{Busemann function} of $\sigma$. Following \cite[Definition~1.3]{BB}, we say that a map $\varphi:\D\to\C^N$ has the \emph{$H$-limit} $L\in\C^N$ at a point $\xi\in\partial\D$ if $\varphi(\lambda_n)\to L$ for every sequence $(\lambda_n)$ in $\D$ which converges to $\xi$ and is contained in the horodisc $\{\lambda\in\D:|\xi-\lambda|^2<R(1-|\lambda|^2)\}$ for some $R>0$.

\begin{corollary}\label{cor:busemann}
Let $\Om$ be as in Theorem~\ref{thm:main}.
\begin{concl}
\item Let $\sigma$ be a geodesic ray of $\Om$, and let $p\in\partial\Om$ be the point at which it lands. Then, for every $a\in\R$, the closure of $\{P\in\Om:b_\sigma(P)<a\}$ meets $\partial\Om$ exactly in $p$.
\item Every complex geodesic of $\Om$ has an $H$-limit at every point of $\partial\D$.
\end{concl}
\end{corollary}

\begin{proof}
(1) Put $Y_j:=\sigma(j)$ and $\Y:=(Y_j)$. Then $Y_j\to p$, and for every $P\in\Om$,
\[
k(P,Y_j)-d(Y_j)=\big(k(P,\sigma(j))-j\big)-\big(k(o,\sigma(j))-j\big)\longrightarrow b_\sigma(P)-b_\sigma(o) .
\]
Hence $\{P\in\Om:b_\sigma(P)<a\}=E_R(\Y)$ with $R:=\exp(2a-2b_\sigma(o))$. By the proof of Proposition~\ref{prop:test}(2), the sequence $\Y$ is admissible. Therefore, (1) follows from Theorem~\ref{thm:contact}(1).

(2) Let $\varphi$ be a complex geodesic of $\Om$, and let $\xi\in\partial\D$. Then $\sigma(t):=\varphi(\xi\tanh t)$, $t\ge0$, is a geodesic ray. By Theorem~\ref{thm:main}(3), it lands at a point $p\in\partial\Om$. For $\lambda\in\D$ and $\mu:=\xi\tanh t$, we have
\[
\frac{\cosh k_\D(\lambda,\mu)}{\cosh t}=\frac{|1-\bar\lambda\mu|}{\cosh t\,\sqrt{(1-|\lambda|^2)(1-|\mu|^2)}}=\frac{|1-\bar\lambda\mu|}{\sqrt{1-|\lambda|^2}}\longrightarrow\frac{|\xi-\lambda|}{\sqrt{1-|\lambda|^2}}
\]
as $t\to\infty$. Since $k_\D(\lambda,\mu)$ and $t$ tend to infinity, it follows that
\[
b_\sigma(\varphi(\lambda))=\tfrac12\log\frac{|\xi-\lambda|^2}{1-|\lambda|^2} .
\]
Let $(\lambda_n)$ be a sequence in $\D$ which converges to $\xi$ and is contained in the horodisc $\{|\xi-\lambda|^2<R(1-|\lambda|^2)\}$. Then the points $\varphi(\lambda_n)$ belong to $\{b_\sigma<\frac12\log R\}$, and they leave every compact subset of $\Om$ because $\varphi$ is an isometry. By (1), we have $\varphi(\lambda_n)\to p$. Thus $p$ is the $H$-limit of $\varphi$ at $\xi$.
\end{proof}

\section{Tangential approach to \texorpdfstring{$F$}{F}}\label{sec:tangent}

In this section, we prove the remaining parts of Theorems~\ref{thm:main} and~\ref{thm:contact}. By \eqref{eq:inside}, the points of a sequential horosphere centered at a point of $F$ approach $F$ in such a way that $\norm{W}$ decays exponentially in the distance from $o$. We now consider points for which this decay is much slower. They are of the form $\iota(z,\lambda)$, where
\[
\iota(z,\lambda):=(z,\lambda e_1)\in\C\times\C^{N-1},\qquad z,\lambda\in\C .
\]
The next lemma allows us to compute some Kobayashi distances in $\Om$ by means of the disc $B:=B(1/2;1/2)=\{\lambda\in\C:|\lambda|^2<\re\lambda\}$.

\begin{lemma}\label{lem:section}
Let $\Om$ be as in Theorem~\ref{thm:main}, and let $B=B(1/2;1/2)$.
\begin{concl}
\item If $(z,w)\in\Om$, then $w_1\in B$. Moreover, $k\big((z,w),(z',w')\big)\ge k_B(w_1,w_1')$ for all $(z,w),(z',w')\in\Om$.
\item If $\lambda\in B$, then $\iota(0,\lambda)\in\Om$. Moreover, $k\big(\iota(0,\lambda),\iota(0,\mu)\big)=k_B(\lambda,\mu)$ for all $\lambda,\mu\in B$.
\end{concl}
\end{lemma}

\begin{proof}
If $(z,w)\in\Om$, then $|w_1|^2\le\norm{w}^2<u=\re w_1$, i.e., $w_1\in B$. Holomorphic maps do not increase the Kobayashi distance, and this gives (1). If $\lambda\in B$, then $\re\lambda>0$, and hence $\rho(\iota(0,\lambda))=|\lambda|^2-\re\lambda<0$. Therefore, $\lambda\mapsto\iota(0,\lambda)$ is a holomorphic map from $B$ into $\Om$, and $k(\iota(0,\lambda),\iota(0,\mu))\le k_B(\lambda,\mu)$. The opposite inequality follows from (1).
\end{proof}

By Lemma~\ref{lem:section}(2), the composition of $\lambda\mapsto\iota(0,\lambda)$ with a biholomorphic map $\D\to B$ is a complex geodesic of $\Om$. Moreover, since $\lambda/2\in B$ for $\lambda\in B$, $(z,w)\mapsto\iota(0,w_1/2)$ is a holomorphic self-map of $\Om$. It has no fixed points, and its iterates converge to $(0,0)$.

We now choose the points which approach $F$ tangentially. For small $s>0$, let
\begin{equation}\label{eq:tangent}
\begin{split}
\xi_s&:=s+i\sqrt{s-s^2},\qquad\nu_s:=1-2\xi_s,\\
\eta_s&:=\exp(-1/(16s)),\qquad\lambda_s:=\xi_s+\eta_s\nu_s .
\end{split}
\end{equation}
Then $|\xi_s|^2=s=\re\xi_s$, i.e., $\xi_s\in\partial B$, and $\nu_s$ is the inward unit normal to $\partial B$ at $\xi_s$. Thus $\lambda_s$ is the point on this normal at depth $\eta_s$. We shall compare it with the point $b_s$ on the same normal at the much larger depth $3s$. Let $Y_s:=\iota(0,\lambda_s)$, and let
\begin{equation}\label{eq:product}
\begin{split}
b_s&:=\xi_s+3s\nu_s,\qquad B_s:=B(b_s;3s-\eta_s/2),\\
\Pi_s&:=\{z\in\C:|\re z|<1-s,\ |\im z|<\sqrt s/2\} .
\end{split}
\end{equation}
The following lemma says that $\Om$ contains the product of the rectangle $\Pi_s$ and the disc $B_s$. As a consequence, the distance from $Y_s=\iota(0,\lambda_s)$ to $\iota(x,b_s)$ has an upper bound which does not depend on $x$.

\begin{lemma}\label{lem:product}
Let $\eta_s$, $\lambda_s$, $b_s$, $B_s$ and $\Pi_s$ be given by \eqref{eq:tangent} and \eqref{eq:product}, and let $Y_s=\iota(0,\lambda_s)$.
\begin{concl}
\item There is $s_0>0$ such that $\lambda_s\in B_s$ and $\iota(\Pi_s\times B_s)\subset\Om$ for $0<s<s_0$.
\item For every $x\in(-1,1)$ there is $s_x>0$ such that, for $0<s<s_x$,
\begin{equation}\label{eq:productest}
k(\iota(x,b_s),Y_s)\le\tfrac12\log(12s/\eta_s) .
\end{equation}
\end{concl}
\end{lemma}

\begin{proof}
(1) We have $|\lambda_s-b_s|=3s-\eta_s<3s-\eta_s/2$, since $\eta_s<3s$ for small $s$, and so $\lambda_s\in B_s$. Moreover, $|b_s-1/2|=1/2-3s$ and $\re b_s=4s-6s^2$. It follows that every $\lambda\in B_s$ satisfies
\[
|\lambda-1/2|<1/2-\eta_s/2\qquad\text{and}\qquad s/2<\re\lambda<7s
\]
if $s$ is small. The first of these inequalities gives $\re\lambda-|\lambda|^2=\frac14-|\lambda-\frac12|^2>\eta_s/4$ for small $s$. For $z\in\Pi_s$, we have $|z|^2<(1-s)^2+s/4<1$ and $(\im z)^2<s/4<\re\lambda$. Therefore, both terms containing $G$ vanish in $\rho(\iota(z,\lambda))$. The last term of $\rho$ satisfies $\eps h(\re\lambda)|z|^2\le\eps\exp(-1/(7s))<\eta_s/4$. Altogether, $\rho(\iota(z,\lambda))<-\eta_s/4+\eta_s/4=0$.

(2) Let $x\in(-1,1)$. If $s$ is small enough, then every point of the real segment $[0,x]$ is the center of a disc of radius $\sqrt s/2$ which is contained in $\Pi_s$. Hence the Kobayashi metric of $\Pi_s$ in the direction of this segment is at most $2/\sqrt s$, and by integration $k_{\Pi_s}(x,0)\le2|x|/\sqrt s$. Since $\Pi_s$ and $B_s$ are biholomorphic to $\D$, their product is biholomorphic to the bidisc, and the Kobayashi distance of the product is the maximum of the distances of the factors. By (1), $\iota$ maps $\Pi_s\times B_s$ into $\Om$. Therefore,
\begin{align*}
k(\iota(x,b_s),Y_s)&\le\max\{k_{\Pi_s}(x,0),\,k_{B_s}(b_s,\lambda_s)\},\\
k_{B_s}(b_s,\lambda_s)&=\atanh\frac{3s-\eta_s}{3s-\eta_s/2}=\tfrac12\log\big(12s/\eta_s-3\big) .
\end{align*}
Now $\frac12\log(12s/\eta_s)=\frac1{32s}+\frac12\log(12s)$, and for small $s$ this is greater than $2/\sqrt s$. Thus both distances in the maximum are bounded by $\frac12\log(12s/\eta_s)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(4)}]
For small $s>0$, put $P_s^\pm:=\iota(\pm1/2,\lambda_s)$. By Lemma~\ref{lem:product}(1), these points belong to $\Om$, and they converge to $(\pm1/2,0)$ as $s\to0$. We show that their Gromov product tends to infinity. The map $z\mapsto\iota(z,\lambda_s)$ sends $\Pi_s$ into $\Om$, and for small $s$ every point of the segment $[-1/2,1/2]$ is the center of a disc of radius $\sqrt s/2$ contained in $\Pi_s$. As in the proof of Lemma~\ref{lem:product}(2), this gives $k(P_s^-,P_s^+)\le2/\sqrt s$. On the other hand, $o=\iota(0,1/2)$, and by Lemma~\ref{lem:section},
\begin{equation}\label{eq:project}
d(P_s^\pm)\ge d(Y_s)=k_B(1/2,\lambda_s)=\tfrac12\log\frac{1-\eta_s}{\eta_s}=\frac1{32s}+o(1) ,
\end{equation}
where we have used that $|\lambda_s-1/2|=1/2-\eta_s$. Consequently,
\[
\gp{P_s^-}{P_s^+}\ge\frac1{32s}-\frac1{\sqrt s}+o(1)\longrightarrow\infty\qquad\text{as }s\to0 .
\]
Choose small numbers $s_j>0$ decreasing to $0$, and put $P_j^\pm:=P_{s_j}^\pm$. By Lemma~\ref{lem:clock}(2), $d\ge\gp{P_j^-}{P_j^+}$ on every geodesic segment joining $P_j^-$ to $P_j^+$. Since $d$ is bounded on every compact set $K\subset\Om$, no such segment intersects $K$ if $j$ is large enough. This proves (4). The other assertions of Theorem~\ref{thm:main} were proved in Lemma~\ref{lem:convex} and in Section~\ref{sec:contact}, and so the proof of the theorem is complete.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:contact}\textup{(2)}]
Let $(s_j)$ be a sequence of small positive numbers decreasing to $0$, and let $\Y:=(Y_{s_j})$. Then $Y_{s_j}\to p_*=(0,0)$, and $\tr E_R(\Y)\subset F$ for every $R>0$ by Proposition~\ref{prop:trace}(2). To prove that $\tr E_R(\Y)=F$, we show that the points $\iota(x,t)$ with $|x|<1$ and small $t>0$ belong to $E_R(\Y)$. Let $x\in(-1,1)$ and $0<t<1/4$. We claim that there is a constant $C_1$, which depends neither on $t$ nor on $x$, such that
\begin{equation}\label{eq:horobound}
\limsup_{s\to0}\big[k(\iota(x,t),Y_s)-d(Y_s)\big]\le\tfrac12\log t+C_1 .
\end{equation}

To prove the claim, we use the triangle inequality for the points $\iota(x,t)$, $\iota(x,b_s)$ and $Y_s$. The distance from $\iota(x,b_s)$ to $Y_s$ is estimated in Lemma~\ref{lem:product}. To estimate the distance from $\iota(x,t)$ to $\iota(x,b_s)$, let $B_*:=B(1/4;1/4)=\{\lambda\in\C:|\lambda|^2<\re\lambda/2\}$. Then $\iota(x,\lambda)\in\Om$ for every $\lambda\in B_*$. Indeed, both terms of $\rho$ containing $G$ vanish at this point, and since $h(u)\le u$ for $u>0$, we have $\rho(\iota(x,\lambda))\le|\lambda|^2-\re\lambda+\eps\re\lambda<0$. Put $\Delta(\lambda):=\frac1{16}-|\lambda-\frac14|^2$. From $|b_s-1/2|=1/2-3s$ and $\re b_s=4s-6s^2$ we obtain
\[
\Delta(b_s)=s-6s^2,\qquad\Delta(t)=t/2-t^2\ge t/4 .
\]
In particular, $b_s\in B_*$ for small $s$. Let $s$ be so small that $|b_s|\le t$, $\Delta(b_s)\ge s/2$ and $s\le t$. Then $|t-b_s|\le2t$, and the formula for the Kobayashi distance in a disc gives
\[
\sinh k_{B_*}(t,b_s)=\frac{|t-b_s|}{4\sqrt{\Delta(t)\Delta(b_s)}}\le\sqrt{2t/s} .
\]
Since $\arsinh v\le\log(1+2v)$ for $v\ge0$ and $s\le t$, it follows that
\[
k(\iota(x,t),\iota(x,b_s))\le k_{B_*}(t,b_s)\le\tfrac12\log(t/s)+C_0,\qquad C_0:=\log(1+2\sqrt2) .
\]
How small $s$ has to be depends on $t$, but $C_0$ does not. We combine this with \eqref{eq:productest} and \eqref{eq:project}. For all sufficiently small $s$, depending on $x$ and $t$, we get
\begin{align*}
k(\iota(x,t),Y_s)-d(Y_s)
&\le\tfrac12\log(t/s)+C_0+\tfrac12\log(12s/\eta_s)-\tfrac12\log\big((1-\eta_s)/\eta_s\big)\\
&=\tfrac12\log t+C_0+\tfrac12\log\frac{12}{1-\eta_s} .
\end{align*}
The large terms cancel, and the claim follows with $C_1:=C_0+\frac12\log12$.

Now let $R>0$. If $0<t<\min\{1/4,Re^{-2C_1}\}$, then the right-hand side of \eqref{eq:horobound} is smaller than $\frac12\log R$, and hence $\iota(x,t)\in E_R(\Y)$. For $t\to0$, we get $(x,0)\in\tr E_R(\Y)$. Since $x\in(-1,1)$ is arbitrary and $\tr E_R(\Y)$ is closed, $F\subset\tr E_R(\Y)$. This proves the assertion about $\Y$.

It remains to find $\Y'$. Consider
\[
\sigma(\theta):=\iota\big(0,(1-\tanh\theta)/2\big),\qquad\theta\ge0 .
\]
By Lemma~\ref{lem:section}(2), $\sigma$ is a geodesic ray. It starts at $o$ and lands at $p_*$. By the proof of Proposition~\ref{prop:test}(2), the sequence $\Y':=(\sigma(j))_{j\ge1}$ is admissible, and Theorem~\ref{thm:contact}(1) gives $\tr E_R(\Y')=\{p_*\}$ for every $R>0$.
\end{proof}

\begin{remark}\label{rem:horofunctions}
As noted in Remark~\ref{rem:contact}, the sequence $\Y=(Y_{s_j})$ in the preceding proof is not admissible. This can also be checked directly. As $s\to0$, we have $\norm{W(Y_s)}=|\lambda_s|\sim\sqrt s$, whereas $d(Y_s)\sim1/(32s)$. Hence, for every fixed $R>0$, \eqref{eq:inside} implies that $Y_{s_j}\notin E_R(\Y)$ for all large $j$. If one wants the functions $k(\cdot,Y_{s_j})-d(Y_{s_j})$ to converge, one can pass to a subsequence for which they converge uniformly on compact subsets of $\Om$. This is possible because $(\Om,k)$ is proper and these functions are $1$-Lipschitz with respect to $k$ and vanish at $o$. The proof above applies to every such subsequence.
\end{remark}

\begin{remark}\label{rem:anypoint}
The point $p_*$ in Theorem~\ref{thm:contact}(2) may be replaced by any point $p=(x_0,0)$ of $F$. For the sequence with contact set $F$, take $\iota(x_s,\lambda_s)$ in place of $Y_s=\iota(0,\lambda_s)$, where $x_s\to x_0$ and $|x_s|\le1-\sqrt s$. The segment $[x,x_s]$ has length at most $2$, and for small $s$ every point of it is the center of a disc of radius $\sqrt s/2$ contained in $\Pi_s$. Thus $2|x|/\sqrt s$ is replaced by $4/\sqrt s$ in the proof of Lemma~\ref{lem:product}, and the rest of the argument does not change. For the sequence with contact set $\{p\}$, take $\iota(x_0,t_j)$ with $t_j\downarrow0$. Since $-\rho(\iota(x_0,t_j))\ge t_j/2$ for large $j$, the estimate \eqref{eq:depth} gives $\norm{W(\iota(x_0,t_j))}=t_j\le Ce^{-2d(\iota(x_0,t_j))}$, and Proposition~\ref{prop:trace}(3) applies.
\end{remark}

\section{Examples that are \texorpdfstring{$\C$}{C}-convex but not convex}\label{sec:cconvex}

In this section, we relate $\Om$ to two notions of convexity which are defined by means of complex lines. The first one is stronger than convexity. Following Nikolov \cite{N}, we say that a convex domain is \emph{$\C$-strictly convex} if every complex affine line which does not intersect the domain meets its boundary in at most one point. Bounded domains with this property are visible by \cite[Theorem~2]{N}, which extends the result for strictly convex domains in \cite{NSa}. Therefore, they have the Denjoy--Wolff property; see the end of Section~\ref{sec:prelim}. The domain $\Om$ is not $\C$-strictly convex: by Lemma~\ref{lem:convex}, the complex line $\{w=0\}$ does not intersect $\Om$, and it meets $\partial\Om$ exactly in $F$.

The second notion is weaker than convexity. A domain in $\C^N$ is \emph{$\C$-convex} if its intersection with every complex affine line is empty or is connected and simply connected. Our example can be transformed into a $\C$-convex domain which is not convex.

\begin{corollary}\label{cor:projective}
For every $N\ge2$ there exists a bounded $\C$-convex domain in $\C^N$ with $C^\infty$-smooth boundary which is not convex, has the Denjoy--Wolff property and is not visible, and all of whose geodesic rays land at boundary points.
\end{corollary}

\begin{proof}
Let $\Om$ be as in Theorem~\ref{thm:main}, and consider the complex projective transformation
\[
\Phi(z,w):=\Big(\frac{z}{1+iz/4},\,\frac{w}{1+iz/4}\Big) .
\]
Since $|z|<2$ on $\overline\Om$, $\Phi$ is defined and biholomorphic on a neighborhood of $\overline\Om$. Its inverse is obtained by replacing $i$ with $-i$. In particular, $\Phi(\Om)$ is a bounded domain with $C^\infty$-smooth boundary.

We first show that $\Phi(\Om)$ is $\C$-convex. Let $\ell$ be a complex affine line which intersects $\Phi(\Om)$. Projective transformations map projective lines to projective lines, and hence $\Phi^{-1}$ maps $\ell\cap\Phi(\Om)$ homeomorphically onto the intersection of $\Om$ with a complex affine line. This intersection is convex, and so $\ell\cap\Phi(\Om)$ is connected and simply connected.

Next, we show that $\Phi(\Om)$ is not convex. The closure of $\Phi(\Om)$ meets $\{w=0\}$ exactly in $\Phi(F)$. The endpoints of this arc have the first coordinates $\pm16/17-4i/17$, and so their midpoint has the first coordinate $-4i/17$. For $x\in[-1,1]$, the real part of $x/(1+ix/4)$ vanishes only if $x=0$, and the corresponding point of $\Phi(F)$ is the origin. Hence the midpoint does not belong to $\Phi(F)$, and the closure of $\Phi(\Om)$ is not convex.

Finally, $\Phi$ is an isometry from $(\Om,k_\Om)$ to $(\Phi(\Om),k_{\Phi(\Om)})$ which extends to a homeomorphism of the closures. Therefore, it maps geodesics to geodesics, and by Theorem~\ref{thm:main}(3) and (4), all geodesic rays of $\Phi(\Om)$ land and $\Phi(\Om)$ is not visible. Let $f$ be a holomorphic self-map of $\Phi(\Om)$. If $f$ has a fixed point, then its orbits are relatively compact in $\Phi(\Om)$. If $f$ has no fixed points, then neither has the holomorphic self-map $T:=\Phi^{-1}\circ f\circ\Phi$ of $\Om$. Since $f^n=\Phi\circ T^n\circ\Phi^{-1}$, Theorem~\ref{thm:main}(2) shows that $(f^n)$ converges to a point of $\partial\Phi(\Om)$ uniformly on compact subsets of $\Phi(\Om)$. Thus \eqref{eq:dichotomy} holds for every $f$, and $\Phi(\Om)$ has the Denjoy--Wolff property.
\end{proof}

In the same way, parts (1)--(4) of Theorem~\ref{thm:main} and Theorem~\ref{thm:contact} carry over from $\Om$ to $\Phi(\Om)$, with $\Phi(F)$ in place of $F$.

\begin{remark}\label{rem:cconvex}
Every visible bounded $\C$-convex domain $D\subset\C^N$ has the Denjoy--Wolff property. In fact, $D$ is complete hyperbolic and taut by \cite[Theorem~1]{NS}, and by the Hopf--Rinow theorem for length spaces, $(D,k_D)$ is a proper geodesic metric space. Thus Propositions~\ref{prop:test} and~\ref{prop:visible} apply to $D$. They show that $(f^n)$ converges to a boundary point for every holomorphic map $f:D\to D$ such that $(f^n)$ is compactly divergent. If $(f^n)$ is not compactly divergent, then all orbits of $f$ are relatively compact in $D$ by a theorem of Abate on taut manifolds \cite[Theorem~1.1]{A91}. Hence \eqref{eq:dichotomy} holds for every $f$.

It is a different question whether $(f^n)$ converges to a boundary point whenever $f$ has no fixed points, as it does in the convex case. For this one needs that $(f^n)$ is compactly divergent if $f$ has no fixed points. If $N\le2$, this is true, because $D$ is contractible by \cite[Theorem~6]{An}, and one can apply a theorem of Abate on acyclic taut manifolds of dimension at most two \cite[Corollary~2.14]{A91}. For $N\ge3$, it is an open question whether all bounded $\C$-convex domains have this property; it is posed in the concluding remarks of \cite{CCS}.
\end{remark}

\section{Complements}\label{sec:complements}

This section contains three complements to the main results. The third one uses the uniqueness of geodesics, which is proved in the first one.

\subsection{Complex visibility}
Bracci and \"Okten \cite[Definition~3.8]{BO} call a bounded convex domain $D$ \emph{complex visible} if for every pair of distinct points $p,q\in\partial D$ there is a compact set $K\subset D$ with the following property: if $(P_j)$ and $(Q_j)$ are sequences in $D$ converging to $p$ and $q$, respectively, and if $\varphi_j$ is a complex geodesic of $D$ whose image contains $P_j$ and $Q_j$, then $\varphi_j(\D)\cap K\neq\emptyset$ for all sufficiently large $j$. By Theorem~\ref{thm:main}(4), there are geodesic segments in $\Om$ which leave every compact subset. A complex geodesic containing such a segment is a larger set, and one has to show that it also leaves every compact subset. We do this by means of the symmetry $(z,w)\mapsto(-z,w)$ of $\Om$ and the following uniqueness statement.

\begin{lemma}\label{lem:unique}
Let $P,Q\in\Om$ be distinct points, and let $\varphi,\psi:\D\to\Om$ be complex geodesics whose images contain $P$ and $Q$. Then there exists $A\in\Aut(\D)$ such that $\psi=\varphi\circ A$.
\end{lemma}

\begin{proof}
Composing $\varphi$ and $\psi$ with automorphisms of $\D$, we may assume that $\varphi(0)=\psi(0)=P$ and $\varphi(r)=\psi(r)=Q$, where $r\in(0,1)$ and $\atanh r=k(P,Q)$. We show that $\varphi=\psi$. Put $\chi:=(\varphi+\psi)/2$. By convexity, $\chi$ is a holomorphic map from $\D$ into $\Om$, and $\chi(0)=P$, $\chi(r)=Q$. Let $\pi:\Om\to\D$ be a holomorphic left inverse of $\varphi$; see Result~\ref{res:geodesics}(2). Then $\pi\circ\chi$ fixes $0$ and $r$, and hence it is the identity by the Schwarz lemma. Therefore, $\chi$ is a complex geodesic as well.

The bounded maps $\varphi,\psi,\chi$ have radial limits $\varphi^*,\psi^*,\chi^*$ at almost every point of $\partial\D$. These limits belong to $\partial\Om$, because $k(P,\varphi(t\xi))=\atanh t\to\infty$ as $t\to1^-$ for every $\xi\in\partial\D$, and the same holds for $\psi$ and $\chi$. Thus, for almost every $\xi\in\partial\D$, the midpoint of $\varphi^*(\xi)$ and $\psi^*(\xi)$ belongs to $\partial\Om$. A real supporting hyperplane of $\Om$ at this midpoint contains both points, and hence the segment $[\varphi^*(\xi),\psi^*(\xi)]$ is contained in $\partial\Om$. By Lemma~\ref{lem:convex}(5), either $\varphi^*(\xi)=\psi^*(\xi)$ or $\varphi^*(\xi)\in F$. In the second case, the first component of $W\circ\varphi$ has the radial limit $0$ at $\xi$. This component is a bounded holomorphic function with positive real part, and hence its radial limit can vanish only on a set of measure zero. Consequently, $\varphi^*=\psi^*$ almost everywhere on $\partial\D$, and $\varphi=\psi$.
\end{proof}

Since the balls of $k$ are convex, the preceding argument also gives the uniqueness of geodesic segments in $\Om$.

\begin{corollary}\label{cor:realunique}
Let $\Om$ be as in Theorem~\ref{thm:main}.
\begin{concl}
\item Any two distinct points $P,Q\in\Om$ are joined by exactly one geodesic segment, up to a translation of the parameter, and this segment is contained in the image of the complex geodesic through $P$ and $Q$.
\item For every geodesic ray $\sigma$ of $\Om$ there is a complex geodesic $\varphi$ of $\Om$ such that $\sigma(t)=\varphi(\tanh t)$ for every $t\ge0$.
\end{concl}
\end{corollary}

\begin{proof}
(1) Let $T>t>0$, and let $\gamma:[0,T]\to\Om$ be a geodesic segment. By Result~\ref{res:geodesics}(1), there are complex geodesics $\varphi$ and $\psi$ with $\varphi(0)=\psi(0)=\gamma(0)$, $\varphi(\tanh T)=\gamma(T)$ and $\psi(\tanh t)=\gamma(t)$. We show that $\varphi=\psi$. Put $\chi:=(\varphi+\psi)/2$ and $R:=\chi(\tanh t)$. Then $R$ is the midpoint of $\varphi(\tanh t)$ and $\gamma(t)$. Since $\chi:\D\to\Om$ is holomorphic, $k(\gamma(0),R)\le t$. Both $\varphi(\tanh t)$ and $\gamma(t)$ have distance $T-t$ from $\gamma(T)$. Since the closed balls of $k$ are convex \cite[Proposition~2.3.46]{A89}, we get $k(R,\gamma(T))\le T-t$, and hence $k(\gamma(0),R)=t$. If $\pi$ is a holomorphic left inverse of a complex geodesic which maps $0$ to $\gamma(0)$ and $\tanh t$ to $R$, then $\pi\circ\chi$ fixes $0$ and $\tanh t$. Therefore, $\chi$ is a complex geodesic, and the second part of the proof of Lemma~\ref{lem:unique} gives $\varphi=\psi$. Thus $\gamma(t)=\varphi(\tanh t)$ for $0\le t\le T$. By Lemma~\ref{lem:unique}, $\varphi$ is determined by $\gamma(0)$ and $\gamma(T)$, and this proves (1).

(2) For $T>0$, let $\varphi_T$ be the complex geodesic with $\varphi_T(\tanh t)=\sigma(t)$ for $0\le t\le T$. By Lemma~\ref{lem:unique}, applied to $\sigma(0)$ and $\sigma(1)$, the map $\varphi_T$ is the same for all $T\ge1$.
\end{proof}

\begin{proposition}\label{prop:complexvisible}
Let $\Om$ be the domain given by \eqref{eq:domain}. Then there exist sequences $(P_j^-)$ and $(P_j^+)$ in $\Om$ converging to $(-1/2,0)$ and $(1/2,0)$, respectively, such that for every compact set $K\subset\Om$ there is $j_0$ with the following property: if $j\ge j_0$, then no complex geodesic of $\Om$ whose image contains $P_j^-$ and $P_j^+$ intersects $K$. In particular, $\Om$ is not complex visible.
\end{proposition}

\begin{proof}
Let $P_j^\pm=\iota(\pm1/2,\lambda_{s_j})$ be the points used in the proof of Theorem~\ref{thm:main}(4), where $s_j\downarrow0$. The map $J(z,w):=(-z,w)$ satisfies $\rho\circ J=\rho$. Thus $J$ is an automorphism of $\Om$, and in particular an isometry for $k$. Moreover, $J\circ J$ is the identity and $J(P_j^-)=P_j^+$.

Let $K\subset\Om$ be a non-empty compact set. Replacing $K$ by $K\cup J(K)$, we may assume that $J(K)=K$. Let $L$ be the diameter of $K$ with respect to $k$, and let $K'$ be the set of points of $\Om$ whose distance from $K$ with respect to $k$ is at most $L/2$. Then $K'$ is compact, and by the proof of Theorem~\ref{thm:main}(4) there is $j_0$ such that no geodesic segment joining $P_j^-$ to $P_j^+$ intersects $K'$ if $j\ge j_0$.

Fix $j\ge j_0$, and let $\varphi$ be a complex geodesic with $\varphi(a)=P_j^-$ and $\varphi(b)=P_j^+$. Assume, to get a contradiction, that $\varphi(x)\in K$ for some $x\in\D$. We show that then the midpoint of the geodesic segment joining $P_j^-$ to $P_j^+$ in $\varphi(\D)$ belongs to $K'$. The map $J\circ\varphi$ is a complex geodesic whose image contains $P_j^+$ and $P_j^-$. By Lemma~\ref{lem:unique}, there is $A\in\Aut(\D)$ such that $J\circ\varphi=\varphi\circ A$. Since $\varphi$ is injective, it follows that $A(a)=b$, $A(b)=a$, and $A\circ A$ is the identity. Thus $A$ maps the geodesic segment of $\D$ joining $a$ and $b$ onto itself and fixes its midpoint $c$. An automorphism of $\D$ of order two which fixes $c$ is conjugate to $\zeta\mapsto-\zeta$ by an automorphism taking $c$ to $0$, and hence $k_\D(x,A(x))=2k_\D(x,c)$. Since $\varphi(A(x))=J(\varphi(x))\in K$, we get
\[
k(\varphi(x),\varphi(c))=k_\D(x,c)=\tfrac12k_\D(x,A(x))=\tfrac12k\big(\varphi(x),\varphi(A(x))\big)\le\tfrac12L .
\]
Hence $\varphi(c)\in K'$. However, $\varphi(c)$ lies on the image under $\varphi$ of the geodesic segment joining $a$ and $b$, which is a geodesic segment joining $P_j^-$ to $P_j^+$. This contradicts the choice of $j_0$.

Finally, by Result~\ref{res:geodesics}(1) there is, for every $j$, a complex geodesic whose image contains $P_j^-$ and $P_j^+$. Hence no compact set has the property required in the definition of complex visibility for the pair $(-1/2,0)$, $(1/2,0)$.
\end{proof}

\begin{remark}\label{rem:complexvisible}
By Theorem~\ref{thm:main}(4) and Proposition~\ref{prop:complexvisible}, the domain $\Om$ is neither essentially visible nor complex visible. Hence, as stated in Remark~\ref{rem:main}, its Denjoy--Wolff property does not follow from \cite[Theorem~4.5]{BO}. Conjecture~3.9 of \cite{BO}, which asserts that visibility and complex visibility are equivalent, is not affected by our example.
\end{remark}

\subsection{The exponent in the definition of the domain}
The number $1/4$ in \eqref{eq:profiles} may be replaced by any number in $(0,1/2)$. The next theorem shows that this range is the best possible.

\begin{theorem}\label{thm:exponent}
Let $\alpha>0$, and let $\Om_\alpha\subset\C^N$, $N\ge2$, be the domain given by \eqref{eq:domain} with $\exp(-r^{-\alpha})$ in place of $\exp(-r^{-1/4})$ in the definition of $G$. Then $\Om_\alpha$ is a bounded convex domain with $C^\infty$-smooth boundary which is not visible, and $\partial\Om_\alpha$ contains no non-constant analytic disc. Moreover, $\Om_\alpha$ has the Denjoy--Wolff property if and only if $\alpha<1/2$.
\end{theorem}

\begin{proof}
The function $G$ is smooth, convex and non-decreasing for every $\alpha>0$, and $G(3)\ge2e^{-1}$. These are the only properties of $G$ used in the proof of Lemma~\ref{lem:convex}, together with the fact that $G$ vanishes exactly on $(-\infty,0]$. Besides Lemma~\ref{lem:convex}, the proof of Theorem~\ref{thm:main}(4) in Section~\ref{sec:tangent} uses only that $G\ge0$ and that $G$ vanishes on $(-\infty,0]$. This gives all the assertions except the last one.

Suppose that $\alpha<1/2$, and put $\kappa:=1/(2\alpha)>1$. In the proof of Lemma~\ref{lem:speed} we now have
\[
\log(1/u)\le\log(2/\tau)+(2/\tau)^{\alpha}\le C\tau^{-\alpha}
\]
for $\tau=(\im z)^2-u>0$ small, where $C$ may also depend on $\alpha$. Hence the exponent $2$ in \eqref{eq:strip} and in the second estimate of \eqref{eq:speeds} is replaced by $\kappa$. Since $\kappa>1$, we have
\[
\int_{-\infty}^{\infty}\frac{dt}{(1+m+|t|)^{\kappa}}=\frac{2}{(\kappa-1)(1+m)^{\kappa-1}} ,
\]
and the right-hand side of \eqref{eq:z} is replaced by $C_{A,\beta}(1+m)^{1-\kappa}$, where $m=\gp{P}{Q}$. This tends to zero as $m\to\infty$, which is all that is used in the proof of Proposition~\ref{prop:trace}. The remaining arguments do not involve $\alpha$. Therefore, Theorems~\ref{thm:main} and~\ref{thm:contact} hold for $\Om_\alpha$, and in particular $\Om_\alpha$ has the Denjoy--Wolff property.

Suppose now that $\alpha\ge1/2$. In this case, $\Om_\alpha$ is less thin near $F$, and it admits a holomorphic self-map such that the first coordinates of its iterates oscillate. Let $B=\{\lambda\in\C:|\lambda|^2<\re\lambda\}$ as in Section~\ref{sec:tangent}. For $\lambda\in B$ and $(z,w)\in\Om_\alpha$ put
\[
g(\lambda):=\tfrac12\sin\big(\tfrac14\log\log(4/\lambda)\big),\qquad
f(z,w):=\big(g(w_1),\tfrac12w_1e_1\big),
\]
where $\log$ is the principal branch. We claim that $f$ maps $\Om_\alpha$ into itself. Let $(z,w)\in\Om_\alpha$. Then $\lambda:=w_1\in B$. Put $\ell:=\log(4/|\lambda|)>\log4$ and $u':=\frac12\re\lambda$. Since $|\arg\lambda|<\pi/2$, the imaginary part of $\frac14\log\log(4/\lambda)$ has modulus at most $\pi/(8\ell)<0.29$. It follows that $|g(\lambda)|<1$, and $y:=\im g(\lambda)$ satisfies $|y|\le\frac12\sinh(\pi/(8\ell))\le1/(4\ell)$. If $y\neq0$, then, since $2\alpha\ge1$ and $|y|<1$,
\[
G(y^2-u')\le y^2\exp(-|y|^{-2\alpha})\le y^2e^{-1/|y|}\le y^2e^{-4\ell}\le y^2|\lambda|^2\le2y^2u'\le u'/10 .
\]
The last inequality holds because $|y|\le1/(4\log4)$ gives $2y^2<1/10$. If $y=0$, then $G(y^2-u')=0$. We also have $|\lambda|^2/4<u'/2$, $G(|g(\lambda)|^2-1)=0$ and $\eps h(u')|g(\lambda)|^2\le\eps u'$. Consequently, $\rho(f(z,w))<u'/2-u'+u'/10+\eps u'<0$, which proves the claim.

The map $f$ has no fixed point, because $\lambda\mapsto\lambda/2$ has no fixed point in $B$. Moreover,
\[
f^n(z,w)=\big(g(2^{1-n}w_1),2^{-n}w_1e_1\big),\qquad n\ge1 .
\]
The numbers $\frac14\log\log(2^{n+1}/w_1)$ have real parts tending to infinity with increments tending to zero, and their imaginary parts tend to zero. Therefore, the set of limit points of every orbit of $f$ is $[-1/2,1/2]\times\{0\}$, and $\Om_\alpha$ does not have the Denjoy--Wolff property.
\end{proof}

\begin{remark}\label{rem:exponent}
Bracci and \"Okten \cite[Theorem~1.2]{BOF} constructed a smoothly bounded convex domain in $\C^2$ without non-constant analytic discs in the boundary for which the Denjoy--Wolff property fails. As in their construction, the map $f$ above depends only on one coordinate, and the limit points of its orbits are the limit points of a function of that coordinate. Since $\Om_\alpha$ is not visible for any $\alpha>0$, Theorem~\ref{thm:exponent} shows that, within this family, visibility does not detect the Denjoy--Wolff property.
\end{remark}

\subsection{Two necessary conditions}
By Theorem~\ref{thm:main}, a bounded convex domain may have the Denjoy--Wolff property without being visible. We now give two conditions which are necessary for the convergence of iterates. The notion of an $H$-limit and the Busemann function $b_\sigma$ of a geodesic ray $\sigma$ were defined before Corollary~\ref{cor:busemann}.

\begin{proposition}\label{prop:necessary}
Let $D\subset\C^N$ be a bounded convex domain.
\begin{concl}
\item Suppose that $D$ has the Denjoy--Wolff property. Then every complex geodesic of $D$ has an $H$-limit at every point of $\partial\D$.
\item Suppose that the iterates of every $k_D$-nonexpansive map $T:D\to D$ without fixed points converge uniformly on compact subsets of $D$ to a point of $\partial D$. Then every geodesic ray of $D$ lands at a point of $\partial D$.
\end{concl}
\end{proposition}

\begin{proof}
(1) Let $\varphi:\D\to D$ be a complex geodesic, and let $\pi:D\to\D$ be a holomorphic left inverse of $\varphi$. Fix $\xi\in\partial\D$. Let $\mathbb H$ be the upper half-plane, and let $c_\xi:\mathbb H\to\D$, $c_\xi(\omega):=\xi(\omega-i)/(\omega+i)$. A computation gives $|\xi-c_\xi(\omega)|^2/(1-|c_\xi(\omega)|^2)=1/\im\omega$. Hence it suffices to show that, for every $\eta>0$, the map $g:=\varphi\circ c_\xi$ has a limit as $|\omega|\to\infty$ in $\{\im\omega\ge\eta\}$, and that this limit does not depend on $\eta$.

Let $A_\pm\in\Aut(\D)$ be the automorphisms with $A_\pm(c_\xi(\omega))=c_\xi(\omega\pm1)$. The holomorphic maps $f_\pm:=\varphi\circ A_\pm\circ\pi:D\to D$ satisfy $f_\pm^n\circ\varphi=\varphi\circ A_\pm^n$ for $n\ge1$. They have no fixed points: if $f_\pm(P)=P$, then $\pi(P)=\pi(f_\pm(P))=A_\pm(\pi(P))$, which is impossible. By the Denjoy--Wolff property, there are $p_\pm\in\partial D$ such that $f_\pm^n\to p_\pm$ uniformly on compact subsets of $D$. Since $g(\omega\pm n)=f_\pm^n(g(\omega))$, we get $g(x+i\eta)\to p_+$ as $x\to+\infty$ and $g(x+i\eta)\to p_-$ as $x\to-\infty$, for every $\eta>0$.

Fix $\eta>0$. For $1\le j\le N$ put $q_j:=(g_j-p_{+,j})(g_j-p_{-,j})$, where the second index denotes the coordinate. Then $q_j$ is a bounded continuous function on $\{\im\omega\ge\eta\}$ which is holomorphic in the interior and tends to zero along the boundary line as $|\re\omega|\to\infty$. It is the Poisson integral of its boundary values, and therefore $q_j(\omega)\to0$ as $|\omega|\to\infty$ in $\{\im\omega\ge\eta\}$. Hence the distance from $g_j(\omega)$ to the set $\{p_{+,j},p_{-,j}\}$ tends to zero. Since the sets $\{\im\omega\ge\eta,\ |\omega|>\varrho\}$, with $\varrho>0$ large, are connected, $g_j$ has a limit as $|\omega|\to\infty$ in $\{\im\omega\ge\eta\}$. This limit is equal to $p_{+,j}$ and to $p_{-,j}$. Thus $p_+=p_-$, and $g(\omega)\to p_+$ as $|\omega|\to\infty$ in $\{\im\omega\ge\eta\}$. This proves (1).

(2) Let $\sigma$ be a geodesic ray of $D$. We construct a nonexpansive map which translates $\sigma$ along itself. The Busemann function satisfies $|b_\sigma(P)-b_\sigma(Q)|\le k_D(P,Q)$ for all $P,Q\in D$, and $b_\sigma(\sigma(t))=-t$ for $t\ge0$. Define
\[
T:D\to D,\qquad T(P):=\sigma\big(1+\max\{0,-b_\sigma(P)\}\big).
\]
Since $\sigma$ is isometric, $T$ is $k_D$-nonexpansive. Furthermore, $T(\sigma(t))=\sigma(t+1)$ for every $t\ge0$. Since $T(D)\subset\sigma([0,\infty))$, it follows that $T$ has no fixed points. By the hypothesis, there is $p\in\partial D$ such that $T^n\to p$ uniformly on the compact set $\sigma([0,1])$. As $T^n(\sigma(t))=\sigma(t+n)$, this means that $\sigma(t)\to p$ as $t\to\infty$.
\end{proof}

\begin{remark}\label{rem:necessary}
Part (1) is observed without details by Bracci and \"Okten \cite[the paragraph after Question~3.7]{BO}, with the same maps $\varphi\circ A\circ\pi$; we have included a proof. The idea goes back to Benini and Bracci \cite[Theorem~1.4]{BB}, who proved that a simply connected domain $D\subsetneq\C$ has the Denjoy--Wolff property if and only if every Riemann map of $D$ has an $H$-limit at every point of $\partial\D$, where the boundary and the limits are taken in the Riemann sphere. Part (2) shows that Theorem~\ref{thm:main}(3) is also a consequence of Theorem~\ref{thm:main}(2).
\end{remark}

In view of the theorem of Benini and Bracci, it is natural to ask whether, for bounded convex domains, the existence of these limits is also sufficient for the Denjoy--Wolff property. The next theorem shows that this is not the case, even if all complex geodesics extend continuously to $\overline\D$.

\begin{theorem}\label{thm:notsufficient}
Let $N\ge2$, and let
\[
D:=\big\{(z,w)\in\C\times\C^{N-1}:\norm{w}^2-\re w_1+G(|z|^2-1)+\eps h(\re w_1)|z|^2<0\big\},
\]
where $G$ and $h$ are given by \eqref{eq:profiles} and $\eps=10^{-3}$. Then $D$ is a bounded convex domain with $C^\infty$-smooth boundary, and the following hold.
\begin{concl}
\item Every complex geodesic of $D$ extends to a continuous map from $\overline\D$ to $\overline D$.
\item Every geodesic ray of $D$ lands at a point of $\partial D$.
\item $D$ does not have the Denjoy--Wolff property.
\end{concl}
\end{theorem}

The domain $D$ is obtained from $\Om$ by deleting the term $G((\im z)^2-\re w_1)$. It is invariant under the rotations $(z,w)\mapsto(e^{it}z,w)$, $t\in\R$. Let $\varphi=(\varphi_z,\varphi_w)$ be a complex geodesic of $D$ with left inverse $\pi$. We shall see that, because of this symmetry, the product of $\varphi_z$ and $(\partial\pi/\partial z)\circ\varphi$ is a quadratic polynomial. This determines the behavior of $\varphi_z$ near the points at which $\varphi_w$ vanishes.

\begin{proof}
Denote by $\rho_0$ the function in the definition of $D$, and put $u=\re w_1$. The proof of Lemma~\ref{lem:convex} applies to $\rho_0$. It shows that $D$ is a bounded convex domain with $C^\infty$-smooth boundary, that $|z|<2$ on $D$, that $D^2\rho_0[V,V]\ge\norm{b}^2+\eps h(u)|a|^2$ for $V=(a,b)$, and that every non-degenerate real segment in $\partial D$ is contained in $F_0:=\{|z|\le1\}\times\{0\}$, which is the set of points of $\partial D$ with $u=0$. Lemma~\ref{lem:balls}, the estimate \eqref{eq:normalbounds}, the first estimate of \eqref{eq:speeds}, and the proofs of Lemma~\ref{lem:unique} and Corollary~\ref{cor:realunique}, with $F_0$ in place of $F$, hold for $D$ as well. We fix a pole in $D$, and $d$ denotes the distance from this pole.

Part (3) is a special case of a theorem of Bracci and \"Okten \cite[Theorem~1.3]{BOF}, by which the Denjoy--Wolff property fails for every bounded convex domain with $C^{1+\epsilon}$-smooth boundary, $\epsilon>0$, which contains a complex affine disc in its boundary. For $D$ there is a simple example, which we include. For $\lambda\in B=\{\lambda\in\C:|\lambda|^2<\re\lambda\}$ put $g(\lambda):=\frac15\exp(i\log\lambda)$, with the principal branch. Then $|g|\le\frac15e^{\pi/2}<1$. Let $f(z,w):=(g(w_1),\frac12w_1e_1)$. For $(z,w)\in D$ and $u':=\frac12\re w_1$ we get $\rho_0(f(z,w))\le\frac14|w_1|^2-u'+\eps u'<0$, and hence $f$ maps $D$ into $D$. It has no fixed point, and $f^n(z,w)=(2^{(1-n)i}g(w_1),2^{-n}w_1e_1)$ does not converge as $n\to\infty$.

Now we prove (1). It suffices to show that a complex geodesic has an unrestricted limit at every point of $\partial\D$. Let $\varphi=(\varphi_z,\varphi_w):\D\to D$ be a complex geodesic, and let $\pi$ be a holomorphic left inverse of $\varphi$. Let $\theta=(\theta_z,\theta_w)$ be the vector of the partial derivatives of $\pi$ along $\varphi$, so that $d\pi_{\varphi(\zeta)}(X)=\theta(\zeta)\cdot X$, where the dot denotes the bilinear product. Then $\theta\cdot\varphi'=1$. In the rest of the proof, the constant $C$ depends on $D$, on its pole and on $\varphi$.

\emph{Step 1. The map $\theta$ is bounded, and for almost every $\xi\in\partial\D$ there is $p(\xi)\in(0,C]$ such that $\bar\xi\theta(\xi)=2p(\xi)\,\partial\rho_0(\varphi(\xi))$.} Here $\partial\rho_0$ is the vector of the derivatives of $\rho_0$ with respect to $z,w_1,\dots,w_{N-1}$. A map with this property is the main tool in the work of Lempert \cite{L} and of Royden and Wong \cite{RWK}; we include the short argument which gives it for $\theta$. The lower bound in \eqref{eq:normalbounds} holds for every point of $D$, by the same proof. Since $\varphi$ is isometric, the Euclidean distance of $\varphi(\zeta)$ to $\partial D$ is at least $(1-|\zeta|)/C$. Since $\pi$ does not increase the Kobayashi metric, it follows that
\[
|\theta(\zeta)\cdot X|\le(1-|\zeta|^2)\frac{C\norm{X}}{1-|\zeta|}\le C\norm{X} ,
\]
and $\theta$ is bounded. Let $v\in D$ and put $q:=\theta\cdot(v-\varphi)$. For $s\in[0,1]$, the map $f_s:=\pi\circ((1-s)\varphi+sv)$ maps $\D$ into $\D$, and $f_s(\zeta)=\zeta+sq(\zeta)+O(s^2)$ as $s\to0^+$ for fixed $\zeta$. We have $k_\D(f_s(\zeta),f_s(0))\le k_\D(\zeta,0)$. Comparing the terms of order $s$, we get
\[
\re\big(\bar\zeta q(\zeta)\big)\le(1-|\zeta|^2)\re\big(\bar\zeta q(0)\big),\qquad\zeta\in\D .
\]
For $|\zeta|\to1$, this gives $\re(\bar\xi\theta(\xi)\cdot(v-\varphi(\xi)))\le0$ for almost every $\xi\in\partial\D$, first for $v$ in a countable dense subset of $D$ and then for all $v\in D$. For almost every $\xi$ we also have $\varphi(\xi)\in\partial D$, and $\theta(\xi)\ne0$ because $\theta$ is bounded and $\theta\cdot\varphi'=1$. Since $\partial D$ is smooth, the real linear form $V\mapsto\re(\bar\xi\theta(\xi)\cdot V)$ is a positive multiple of the differential of $\rho_0$ at $\varphi(\xi)$, which is the assertion. The bound on $p$ holds because $\theta$ is bounded and $\partial\rho_0\neq0$ on $\partial D$.

\emph{Step 2. The map $\varphi_w$ extends to a H\"older continuous map on $\overline\D$ with exponent $1/2$.} We apply \eqref{eq:speeds} to the composition of $\varphi$ with an automorphism of $\D$ which maps $0$ to $\zeta$. This gives $(1-|\zeta|^2)\norm{\varphi_w'(\zeta)}\le Ce^{-d(\varphi(\zeta))}\le C(1-|\zeta|)^{1/2}$, and the assertion follows from the theorem of Hardy and Littlewood.

Fix $\xi_0\in\partial\D$. Suppose first that $\varphi_w(\xi_0)\ne0$. If $\zeta_n,\zeta_n'\to\xi_0$ and $\varphi(\zeta_n)\to P$, $\varphi(\zeta_n')\to Q$ with $P\ne Q$, then the Gromov products of $\varphi(\zeta_n)$ and $\varphi(\zeta_n')$ tend to infinity, because this is so for $\zeta_n$ and $\zeta_n'$ in $\D$. By Lemma~\ref{lem:segment}, we get $P,Q\in F_0$ as in the proof of Lemma~\ref{lem:localize}, and this contradicts $\varphi_w(\xi_0)\neq0$. Hence $\varphi$ has a limit at $\xi_0$. From now on we assume that $\varphi_w(\xi_0)=0$.

\emph{Step 3. The function $\Lambda:=\varphi_z\theta_z$ is a polynomial.} Put $E:=G'(|z|^2-1)+\eps h(u)$. Since $\partial\rho_0/\partial z=\bar zE$, Step 1 gives
\begin{equation}\label{eq:momentum}
\bar\xi\Lambda(\xi)=2p(\xi)|\varphi_z(\xi)|^2E(\varphi(\xi))\ge0\qquad\text{for almost every }\xi\in\partial\D .
\end{equation}
Since $\Lambda$ is bounded and holomorphic and $\bar\xi\Lambda(\xi)$ is real, a comparison of Fourier coefficients gives $\Lambda(\zeta)=a+b\zeta+\bar a\zeta^2$ with $b\in\R$. On $\partial D$ we have $G(|z|^2-1)\le u\le\norm{w}$. As $\xi\to\xi_0$, it follows that $u(\varphi(\xi))\to0$ and $E(\varphi(\xi))\to0$, and hence $\Lambda(\xi_0)=0$. The non-negative function $\xi\mapsto\bar\xi\Lambda(\xi)=b+2\re(a\bar\xi)$ on $\partial\D$ vanishes at $\xi_0$, and hence it is equal to $|a|\,|\xi-\xi_0|^2$. Consequently, $\Lambda(\zeta)=-|a|\bar\xi_0(\zeta-\xi_0)^2$.

If $a=0$, then $\varphi_z=0$ almost everywhere on $\partial\D$, because $E>0$ where $u>0$, and $u(\varphi(\xi))=0$ only on a set of measure zero. Thus $\varphi_z\equiv0$, and $\varphi$ has the limit $0$ at $\xi_0$.

\emph{Step 4. The case $a\neq0$.} Now $\varphi_z$ has no zeros in $\D$, and $|\varphi_z(\zeta)|=|\Lambda(\zeta)|/|\theta_z(\zeta)|\ge|\zeta-\xi_0|^2/C$. Let $\chi$ be a holomorphic logarithm of $\varphi_z$. The harmonic functions $\log2-\re\chi$ and $\re\chi-2\log|\zeta-\xi_0|+C$ are positive. The first of them shows that the boundary measure of $\re\chi$ has no positive singular part, and the second one shows that it has no negative singular part. Therefore, $\re\chi$ is the Poisson integral of $L(\xi):=\log|\varphi_z(\xi)|$. By Step 2, we have $u(\varphi(\xi))\le C|\xi-\xi_0|^{1/2}$, and \eqref{eq:momentum} gives
\[
|a|\,|\xi-\xi_0|^2\le CG'(|\varphi_z(\xi)|^2-1)+C\exp\bigl(-|\xi-\xi_0|^{-1/2}/C\bigr) .
\]
Since the last term is much smaller than $|\xi-\xi_0|^2$ near $\xi_0$, it follows that $G'(|\varphi_z(\xi)|^2-1)>0$, i.e., $|\varphi_z(\xi)|>1$, for almost every $\xi$ near $\xi_0$. On the other hand, $G(|\varphi_z(\xi)|^2-1)\le u(\varphi(\xi))\le C|\xi-\xi_0|^{1/2}$, and as in the proof of Lemma~\ref{lem:speed} this gives $|\varphi_z(\xi)|^2-1\le C(\log(1/|\xi-\xi_0|))^{-4}$. Thus
\[
0\le L(\xi)\le C\big(\log(1/|\xi-\xi_0|)\big)^{-4}\qquad\text{for almost every }\xi\text{ near }\xi_0 .
\]

Let $c_{\xi_0}:\mathbb H\to\D$ be the map defined in the proof of Proposition~\ref{prop:necessary}, for the point $\xi_0$. As in that proof, we first show that, for every $\eta>0$, the map $\varphi\circ c_{\xi_0}$ has a limit as $|\omega|\to\infty$ in $\{\im\omega\ge\eta\}$ which does not depend on $\eta$. Write $L(x)$ for $L(c_{\xi_0}(x))$, $x\in\R$. Then $L\in L^1(dx/(1+x^2))$, there is $x_0>1$ such that $0\le L(x)\le C(\log|x|)^{-4}$ for $|x|\ge x_0$, and, for a real constant $\beta$,
\[
\chi(c_{\xi_0}(\omega))=i\beta+\frac1{\pi i}\int_{\R}L(x)\Big(\frac1{x-\omega}-\frac x{1+x^2}\Big)dx,\qquad\omega\in\mathbb H .
\]
Since $\int_{|x|>x_0}L(x)|x|^{-1}dx<\infty$, and since the integral of $L(x)(x-\omega)^{-1}$ over $|x|\le x_0$ tends to zero as $|\omega|\to\infty$, it suffices to show that the integral of $L(x)(x-\omega)^{-1}$ over $|x|>x_0$ tends to zero as $|\omega|\to\infty$ in $\{\im\omega\ge\eta\}$. Put $t:=|\omega|$. The integral over $x_0<|x|<t/2$ has modulus at most $\frac2t\int_{x_0<|x|<t/2}L(x)\,dx$, which tends to zero. The integral over $|x|>2t$ has modulus at most $2\int_{|x|>2t}L(x)|x|^{-1}dx$, which tends to zero. The remaining part has modulus at most
\[
C(\log t)^{-4}\int_{|x|\le2t}\frac{dx}{|x-\omega|}\le C(\log t)^{-4}\big(1+\log(t/\eta)\big)\longrightarrow0 .
\]
Hence $\chi\circ c_{\xi_0}$, and therefore $\varphi_z\circ c_{\xi_0}$, has a limit as $|\omega|\to\infty$ in $\{\im\omega\ge\eta\}$ which does not depend on $\eta$. We denote this limit by $z_0$.

\emph{Step 5. The unrestricted limit in the case $a\neq0$.} Put $\psi=(\psi_z,\psi_w):=\varphi\circ c_{\xi_0}$ and $\omega=x+iy$. We claim that there is $x_1>x_0$ such that
\begin{equation}\label{eq:halfpower}
|\psi_z'(x+iy)|\le Cy^{-1/2}\qquad\text{for }|x|\ge x_1\text{ and }0<y\le\tfrac12 .
\end{equation}
Given this, $|\psi_z(x+iy)-\psi_z(x+i\eta)|\le2C\eta^{1/2}$ for $|x|\ge x_1$ and $0<y\le\eta\le\frac12$. Since $\psi_z(\omega)\to z_0$ as $|\omega|\to\infty$ in $\{\im\omega\ge\eta\}$ for every $\eta>0$, it follows that $\psi_z(\omega)\to z_0$ as $|\omega|\to\infty$ in $\mathbb H$, i.e., $\varphi_z$ has the limit $z_0$ at $\xi_0$. Together with Step 2, this proves (1).

To prove \eqref{eq:halfpower}, we first bound $|\psi_z|$ from below. By Step 4, $G'(|\varphi_z(\xi)|^2-1)\ge|\xi-\xi_0|^2/C$ for almost every $\xi\in\partial\D$ near $\xi_0$. Hence, after increasing $x_0$, we have
\[
L(x)\ge M(x):=\tfrac12\log\big(1+(2\log|x|+C)^{-4}\big)\qquad\text{for almost every }x\text{ with }|x|\ge x_0 .
\]
Let $0<y\le1$ and let $|x|$ be large. In the Poisson integral for $\log|\psi_z(x+iy)|$, the part over $|x'|\le x_0$ is at least $-C/x^2$. Since $|M'(s)|\le C/|s|$ and since the Poisson kernel at $x+iy$ gives mass at most $C/|x|$ to $\{|x'-x|\ge|x|/2\}$, the other part is at least $M(x)-C|x|^{-1}\log|x|$. This error is much smaller than $(\log|x|)^{-5}$, and therefore $|\psi_z(x+iy)|^2-1\ge(2\log|x|+C)^{-4}$ with a larger constant $C$. We conclude that
\[
G'\big(|\psi_z(x+iy)|^2-1\big)\ge\frac1{Cx^2}\qquad\text{for }0<y\le1\text{ and }|x|\text{ large}.
\]
Now let $0<y\le\frac12$, and let $U$ be the disc with center $\omega=x+iy$ and radius $y/2$. By the proof of Lemma~\ref{lem:convex}(2), the function $\rho_0(z,w)-G(|z|^2-1)$ is convex on $\{|z|<2\}$. Hence its composition with $\psi$ is subharmonic, and since $G''\ge0$, we have
\[
\Delta(\rho_0\circ\psi)\ge\Delta\big(G(|\psi_z|^2-1)\big)\ge4G'(|\psi_z|^2-1)|\psi_z'|^2\ge\frac{|\psi_z'|^2}{Cx^2}\qquad\text{on }U .
\]
As $|\psi_z'|^2$ is subharmonic and $\rho_0\circ\psi<0$, Jensen's formula on $U$ gives $y^2|\psi_z'(\omega)|^2/(Cx^2)\le-\rho_0(\psi(\omega))$. On the other hand, by \eqref{eq:depth} and since $\varphi$ is isometric,
\[
-\rho_0(\psi(\omega))\le Ce^{-2d(\psi(\omega))}\le C\big(1-|c_{\xi_0}(\omega)|^2\big)=\frac{4Cy}{|\omega+i|^2}\le\frac{Cy}{x^2} ,
\]
and \eqref{eq:halfpower} follows.

Finally, let $\sigma$ be a geodesic ray of $D$. By Corollary~\ref{cor:realunique}(2), applied to $D$, there is a complex geodesic $\varphi$ with $\sigma(t)=\varphi(\tanh t)$ for every $t\ge0$. Hence (2) follows from (1).
\end{proof}

Note that the boundary of the domain $D$ in Theorem~\ref{thm:notsufficient} contains the analytic disc $\{|z|<1\}\times\{0\}$. By part (3) and the end of Section~\ref{sec:prelim}, $D$ is not visible. Since all of its complex geodesics extend continuously to $\overline\D$, this gives an affirmative answer to \cite[Question~3.7]{BO}, which asks for a bounded convex domain with these two properties. By Corollary~\ref{cor:busemann}, every complex geodesic of $\Om$ has an $H$-limit at every point of $\partial\D$. We do not know whether every complex geodesic of $\Om$ extends continuously to $\overline\D$; if this is true, then $\Om$ is an example of this kind whose boundary contains no non-constant analytic disc.

\end{document}